\documentclass[11pt,a4paper,reqno,twoside]{amsart}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm}
\ifdefined\XeTeXversion
  \usepackage{lmodern}
  \IfFileExists{TeXGyreTermesX-Regular.otf}{%
    \usepackage[no-math]{fontspec}
    \setmainfont{TeXGyreTermesX}[Extension=.otf,UprightFont=*-Regular,
      BoldFont=*-Bold,ItalicFont=*-Italic,BoldItalicFont=*-BoldItalic]}{}
\else
  \IfFileExists{newtxtext.sty}{\usepackage{newtxtext,newtxmath}}%
    {\usepackage{txfonts}}
\fi
\usepackage[protrusion=true]{microtype}
\usepackage[textwidth=155mm,textheight=245mm,centering,headsep=7mm,headheight=16pt]{geometry}
\IfFileExists{newtxtext.sty}{}{\geometry{textwidth=155mm,textheight=246mm}}
\usepackage{enumitem,needspace}
\usepackage{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta}
\definecolor{ink}{RGB}{20,55,85}
\usepackage[unicode,colorlinks=true,allcolors=ink,bookmarksnumbered=true]{hyperref}
\hypersetup{pdftitle={Higher-genus counterexamples to the Thomas\textendash Yau Conjecture on K3 surfaces},
 pdfauthor={Jia-Lin Hsu, Chun-Kai Lien},
 pdfsubject={Higher-genus Lagrangian surfaces, Thomas stability and the flow of tori on K3 surfaces},
 pdfkeywords={higher-genus Lagrangian surfaces, Thomas-Yau conjecture, nodal curves, K3 surfaces, Hamiltonian isotopy, singularity time}}
\usepackage{bookmark}
\bookmarksetup{depth=3}

\makeatletter
\g@addto@macro\@adjustvertspacing{%
  \abovedisplayskip=9pt plus 2pt minus 2pt
  \belowdisplayskip=9pt plus 2pt minus 2pt
  \abovedisplayshortskip=5pt plus 2pt minus 1pt
  \belowdisplayshortskip=8pt plus 2pt minus 2pt
  \jot=5pt}
\renewcommand{\@settitle}{%
  \global\topskip20pt\relax
  \begin{center}\normalfont\bfseries\fontsize{15.5}{19}\selectfont
  \@title\par\end{center}}
\renewcommand{\@setauthors}{%
  \begingroup
  \def\and{\hspace{2.6em}}%
  \centering\normalfont\large\authors\par
  \endgroup}
\renewcommand{\section}{\@startsection{section}{1}{\z@}%
  {-21pt plus -4pt minus -3pt}{9pt plus 2pt minus 2pt}%
  {\normalfont\large\bfseries\centering}}
\renewcommand{\subsection}{\@startsection{subsection}{2}{\z@}%
  {-15pt plus -3pt minus -2pt}{4pt plus 1pt minus 1pt}%
  {\normalfont\normalsize\bfseries\raggedright}}
\renewcommand{\@secnumfont}{\bfseries}

\makeatother
\newtheoremstyle{spaced}{10pt plus 3pt minus 2pt}{9pt plus 2pt minus 2pt}%
  {\itshape}{}{\bfseries}{.}{.55em}{}
\theoremstyle{spaced}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheoremstyle{spaceddefinition}{10pt plus 3pt minus 2pt}{9pt plus 2pt minus 2pt}%
  {\normalfont}{}{\bfseries}{.}{.55em}{}
\theoremstyle{spaceddefinition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{spaced}
\newcommand{\dist}{\operatorname{dist}}
\numberwithin{equation}{section}
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=2.15em,topsep=7pt,itemsep=6pt,parsep=0pt}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\PP}{\mathbb P}
\newcommand{\e}{\varepsilon}
\newcommand{\ii}{\mathrm i}
\newcommand{\dd}{\mathrm d}
\newcommand{\hsim}{\sim_{\mathrm H}}
\newcommand{\pbase}{\varpi}
\newcommand{\hext}{w}
\newcommand{\Tsel}{T_{\bullet}}

\newcommand{\dHaus}{d_H}
\newcommand{\dmu}{\,\dd\mu}
\newcommand{\HH}{\mathcal H}
\newcommand{\sff}{\mathrm{II}}
\newcommand{\Area}{\operatorname{Area}}
\newcommand{\Real}{\operatorname{Re}}
\newcommand{\Imag}{\operatorname{Im}}
\newcommand{\norm}[1]{\lVert#1\rVert}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\Sz}{Sz\'ekelyhidi}
\newcommand{\doititle}[2]{\href{https://doi.org/#1}{\emph{#2}}}
\allowdisplaybreaks[1]
\AddToHook{env/theorem/before}{\Needspace{6\baselineskip}}
\AddToHook{env/lemma/before}{\Needspace{5\baselineskip}}
\AddToHook{env/proposition/before}{\Needspace{5\baselineskip}}
\AddToHook{env/corollary/before}{\Needspace{5\baselineskip}}
\AddToHook{cmd/subsection/before}{\Needspace{7\baselineskip}}
\AddToHook{cmd/section/before}{\Needspace{9\baselineskip}}
\AddToHook{env/proof/before}{\Needspace{3\baselineskip}}

\newtheorem{mainthm}{Theorem}
\renewcommand{\themainthm}{\Alph{mainthm}}
\AddToHook{env/mainthm/before}{\Needspace{7\baselineskip}}

\title[Higher-genus counterexamples to the Thomas--Yau Conjecture on K3 surfaces]%
{Higher-genus counterexamples\\
to the Thomas--Yau Conjecture on K3 surfaces}
\author{Jia-Lin Hsu \and Chun-Kai Lien}
\date{}
\begin{document}

\begin{abstract}
For every $g\ge2$ we give counterexamples to the smooth forms of the
conjectures of Thomas and Thomas--Yau using embedded graded Lagrangian
surfaces of genus $g$ on a hyperk\"ahler K3 surface. In a single primitive
homology class we construct uncountably many Hamiltonian isotopy classes
of such surfaces. They are indecomposable and hence stable in the sense
of Thomas, yet no class contains a smooth special Lagrangian.
In each class every area-minimizing sequence converges to the same
irreducible one-nodal curve, and distinct classes have distinct limits.

In genus one we construct Hamiltonian isotopic tori on an elliptic K3
surface. They agree near a neck, have arbitrarily small angle and
calibration energy, and are flow-stable in the sense of Neves.
Varying only the exterior yields both finite-time singularities and
immortal flows converging to a nodal fiber. The normalized waist area
converges to the difference of a heat solution's values at the two
preimages of the node. Time slices realize every embedded or
immersed lifetime in $(0,\infty]$ in one Hamiltonian class.
\end{abstract}

\maketitle
\markboth{Higher-genus counterexamples to the Thomas--Yau Conjecture on K3 surfaces}%
{Higher-genus counterexamples to the Thomas--Yau Conjecture on K3 surfaces}
\vspace{-1.6\baselineskip}
% The contents are generated from the section and subsection titles.
\begingroup
\makeatletter
\hypersetup{linktoc=all}
\linespread{1}\fontsize{9.7}{10.7}\selectfont
\setlength{\parskip}{0pt}
\renewcommand{\contentsnamefont}{\large\bfseries}
\def\l@section{\@tocline{1}{1.5pt}{0pt}{1.65em}{\bfseries}}
\def\l@subsection{\@tocline{2}{0pt}{1.65em}{2.7em}{}}
\renewcommand{\tocsection}[3]{\@ifnotempty{#2}{\makebox[1.65em][l]{#2.}}#3}
\renewcommand{\tocsubsection}[3]{\makebox[2.7em][l]{#2}#3}
\let\ref\getrefnumber
\pdfbookmark[1]{Contents}{paper.contents}
\tableofcontents
\makeatother
\endgroup
\clearpage
\section{Introduction}

\subsection{Stability and nonattainment}\label{sec:intro-stability}
Thomas \cite[Conjecture~5.2]{Th} conjectured that a graded Lagrangian
is stable if and only if its Hamiltonian deformation class contains a
special Lagrangian, which is then unique. Thomas and Yau
\cite[Conjecture~7.3]{TY} proposed two conditions, either of which
should ensure that mean curvature flow exists for all time and converges
to such a representative. We consider these conjectures for smooth
closed embedded Lagrangians and ambient Hamiltonian isotopy.

Both proposals test graded connect sums. Thomas and Yau \cite[\S1]{TY}
noted that other degenerations might occur. In their study of neck
pinches with a tangent flow consisting of two transverse planes,
Lotay, Schulze and \Sz\ \cite[Theorem~1.3]{LSS} distinguish whether
cutting the neck disconnects the surface. Smoothing a node of an irreducible curve
creates a nonseparating waist. Pinching it lowers the genus of the
normalization by one. For $g\ge2$ we choose a K3 surface on which our
examples admit no graded connect-sum decomposition.

On a Calabi--Yau surface $(X,\omega,\Omega)$ write $L\hsim L'$
for ambient Hamiltonian isotopy with the induced orientations.
A decomposition $L\hsim L_1\# L_2$ is a graded connect sum of
pointwise or clean relative type \cite[\S\S4--5]{Th},
\cite[\S\S3,7]{TY}. The summands are nonempty closed embedded
graded Lagrangians, possibly disconnected. We allow multiple transverse intersections and clean circles.

Write $\theta_L$ for the lifted angle and $Z$ for the period map,
\[
 \Omega|_L=e^{\ii\theta_L}\dmu_L,\qquad
 Z(b)=\int_b\Omega,\quad b\in H_2(X,\Z).
\]
Put $Z_i=Z([L_i])$. For $Z_i\ne0$ let $\phi_i$ denote the lift
of $\arg Z_i$ determined by the grading, when defined.
Stability \cite[Definition~5.1]{Th} excludes decompositions
with $\phi_1\ge\phi_2$.
For $Z([L])>0$, Thomas and Yau \cite[(7.1)--(7.2)]{TY} propose
two tests, each applied to all decompositions.
\begin{align}
 [\phi_1,\phi_2]&\nsubseteq
       (\min_L\theta_L,\max_L\theta_L),\tag{TY1}\label{eq:ty1}\\
 \Area(L)&\le |Z_1|+|Z_2|.\tag{TY2}\label{eq:ty2}
\end{align}
The endpoints of $[\phi_1,\phi_2]$ may occur in either order.

\begin{mainthm}\label{main:A}
\pdfbookmark[3]{Theorem \themainthm. All genera at least two}{result.mainA}%
For each $g\ge2$ there is a hyperk\"ahler K3 surface carrying uncountably
many Hamiltonian isotopy classes $\HH$ of embedded graded Lagrangians of genus $g$.
They represent a single primitive class $f$ with $f^2=2g-2$.
Each $\HH$ has the following properties.
\begin{enumerate}
\item No member of $\HH$ admits a graded connect-sum decomposition.
\item There is a smooth family $N_s\in\HH$ with $\norm{\theta_{N_s}}_\infty\to0$
and $\Area(N_s)\to Z(f)>0$ as $s\downarrow0$.
\item No member of $\HH$ is special Lagrangian. All area-minimizing
sequences in $\HH$ converge to the same irreducible one-nodal
curve $D_{\HH}$ as currents and as area measures.
\end{enumerate}
The limiting curves $D_{\HH}$ are pairwise distinct.
\end{mainthm}

By \textup{(i)} every member of $\HH$ is stable in the sense of
Thomas and satisfies both flow tests vacuously. By \textup{(iii)}
the area infimum is unattained and the convergence conclusion of
\cite[Conjecture~7.3]{TY} fails even for the small-angle family
in \textup{(ii)}. We make no claim about equivalence in the Fukaya
category or variants with additional Floer hypotheses.

\Needspace{5\baselineskip}
Can mean curvature flow itself pinch the nonseparating waist and
converge to the nodal curve? For small $s$, any flow from $N_s$
that stays embedded for all time converges to $D_{\HH}$ as currents,
as area measures and in Hausdorff distance (see the discussion after
Lemma~\ref{lem:displacement}). Whether these flows are immortal remains open.

\subsection{Finite and infinite lifetimes}\label{sec:intro-lifetimes}
In genus one we can realize this degeneration by an immortal flow.
Neves \cite[Theorem~6.1]{Neves} showed that every Hamiltonian class
under consideration contains an initial Lagrangian whose flow becomes
singular in finite time. We obtain both behaviors in one class while
fixing the initial neck and keeping the angle and calibration energy small.
Only the exterior varies.

On an elliptic K3 surface let $C_0$ be a nodal fiber with node $p$
and $C_s$ nearby regular fibers, special Lagrangian after hyperk\"ahler
rotation. Write $T_{\mathrm{emb}}$ and $T$ for the maximal embedded and
immersed lifetimes. At $T<\infty$ a singular point is a limit of
flow points where $|\sff|\to\infty$ as $t\uparrow T$. We write
$\Phi_t^\chi$ for the flow of $X_\chi$ with $\iota_{X_\chi}\omega=-\dd\chi$,
and $b(s)\sim s\log(1/s)$ for the action in \eqref{eq:actions}.

For tori we verify both tests whenever $Z_1Z_2\ne0$, using all
lifts in \eqref{eq:ty1}. This covers all almost-calibrated summands,
as required for flow-stability in the sense of Neves
\cite[Definition~1.1 and Remark~1.2]{Neves}. A zero-period summand
would be disconnected by Lemma~\ref{lem:nonzero}, with angle
oscillation at least $\pi$. Its phase is undefined, and
\eqref{eq:ty2} would require $\Area(L)\le Z(f)$ in the fiber class $f$.

\begin{mainthm}\label{main:B}
\pdfbookmark[3]{Theorem \themainthm. Finite and infinite lifetimes}{result.mainB}%
There is an elliptic K3 surface carrying a Hamiltonian class $\HH$
of embedded Lagrangian tori in the fiber class $f$. In $\HH$ the area infimum
$Z(f)>0$ is unattained and there is no smooth special Lagrangian.
One can choose a smooth minimizing family $M_s^0\in\HH$ and an autonomous
Hamiltonian $\chi$ supported away from $p$ so that the following hold
for $M_s^r=\Phi^\chi_{r b(s)}(M_s^0)$, $r\ge0$.
\begin{enumerate}
\item For each $0<r_0<1$ there is $s_0>0$ such that for $0<s<s_0$
and $0\le r\le r_0$ the flow stays embedded for all time and
converges to $C_0$, smoothly off $p$.
\item $T_{\mathrm{emb}}(M_s^r)\to\infty$ as $(s,r)\to(0,1)$.
\item For each $r>1$ the flow becomes singular in finite time for all
sufficiently small $s>0$. There is a decreasing diffeomorphism
$\tau:(1,\infty)\to(0,\infty)$ such that for any singular point $x_s^r$
at time $T(M_s^r)$,
\[
 T_{\mathrm{emb}}(M_s^r)\longrightarrow\tau(r),\qquad
 (x_s^r,T(M_s^r))\longrightarrow(p,\tau(r))\qquad(s\downarrow0)
\]
uniformly on compact subintervals of $(1,\infty)$.
\end{enumerate}
For bounded $r$ and small $s$ the tori are almost calibrated, agree
with $C_s$ on a fixed neighborhood of $p$ and satisfy both tests
for nonzero summand periods. Their angles tend uniformly to zero.
\end{mainthm}

At $r=1$ the first odd mode of the exterior heat flow vanishes.
Whether $T(M_s^1)=\infty$ for fixed small $s$ remains open.
The same limiting lifetimes occur in classes containing smooth special
Lagrangians.

\begin{corollary}\label{cor:classes}
\pdfbookmark[3]{Corollary \thecorollary. Classes with smooth representatives}{result.classes}%
The special Lagrangian fibers $C_{s^2}$ for small $s>0$ lie in
pairwise distinct Hamiltonian classes. There is a smooth family
$L_s^0\hsim C_{s^2}$ such that, with the Hamiltonian $\chi$ of
Theorem~\ref{main:B}, the tori
\[
 L_s^r=\Phi^\chi_{r(b(s)-b(s^2))}(L_s^0),\qquad r\ge0,
\]
satisfy \textup{(ii)} and \textup{(iii)} of Theorem~\ref{main:B} with
the same $\tau$, as well as its final assertions about the initial tori.
For each $0<r_0<1$ and all sufficiently small $s>0$, the flow from
$L_s^r$ stays embedded for all time and converges smoothly to $C_{s^2}$
for every $0\le r\le r_0$.
\end{corollary}
\par\Needspace{9\baselineskip}
Theorem~\ref{main:B} prescribes the limiting lifetime with the neck
fixed for each $s$. Taking later embedded slices in $\HH$ gives exact
lifetimes, though the neck may change.

\begin{corollary}[Prescribed lifetimes]\label{cor:prescribed}
\pdfbookmark[3]{Corollary \thecorollary. Prescribed lifetimes}{result.prescribed}%
Fix $\Tsel\in\{T_{\mathrm{emb}},T\}$. For every $u\in(0,\infty]$
and $\e>0$, the class $\HH$ of Theorem~\ref{main:B} contains an
embedded torus $L$ with $\Tsel(L)=u$. It satisfies \eqref{eq:ty1} and \eqref{eq:ty2}
for every decomposition with nonzero summand periods, and
\[
 \|\theta_L\|_\infty+\Area(L)-Z(f)<\e .
\]
\end{corollary}

\Needspace{4\baselineskip}
Lotay and Oliveira~\cite{LO} studied circle-invariant neck pinches in
ALE and ALF hyperk\"ahler four-manifolds. In Gibbons--Hawking spaces,
Lee and Tsai~\cite[Theorem~1.1]{LT26} quantified curvature blow-up for certain
circle-invariant spheres converging to chains of special Lagrangian spheres.
On an elliptic K3, \Sz\
\cite[Theorem~2]{Sz} obtained finite-time singularities with arbitrarily
small angle oscillation in classes containing special Lagrangians.
Ochoa Flores \cite[Theorem~8]{OF} perturbed graphical Eguchi--Hanson
flows to obtain convergence to special Lagrangian spheres on a Kummer K3.
In complex dimensions $\ge3$, Su, Tsai and Wood~\cite{STW} constructed
an immortal flow converging to two intersecting tori.

\subsection{Outline of the proofs}\label{sec:intro-outline}
We smooth an irreducible nodal curve $D$ and cancel the resulting
actions on the exterior (\hyperlink{proofmap}{Figure~\ref*{fig:dependencies}}).
A transverse representative of this class avoiding the node meets $D$
at least $2g+2$ times, with signed count $2g-2$. Averaging the negative
intersections over Hamiltonian perturbations gives \eqref{eq:tubemass}.
Thus every minimizing limit contains $D$, which exhausts its mass.

\Needspace{6\baselineskip}
For our tori the meridian action vanishes. The complementary action $c$
fixes the Hamiltonian class and, for immortal flows, the limiting fiber
$C_{b^{-1}(c)}$ (Theorem~\ref{immortal}). Write $\pi a(t)$ for the
signed area of the projected waist and $B(t)=b(a(t))$ for its action,
with $a(0)=s$.

Joyce \cite[Principle~3.9(a) and Remark~3.17(c)]{Joyce} suggested
that the exterior can drive the evolution of a small neck and that
the phase difference between the two sheets governs whether it
shrinks or grows. On the normalization $\widetilde C_0$, the exterior
potential $h$ is odd under the reflection exchanging the points $q_1,q_2$
over the node and equals $1/2,-1/2$ near them, respectively. Set
\[
 j_h(t)=(e^{t\Delta}h)(q_1)-(e^{t\Delta}h)(q_2).
\]
For the families in \eqref{eq:nearby}, the conserved action satisfies
$c_i\ge0$ and $c_i=o(b(s_i))$. Theorem~\ref{thm:heat} gives
\begin{equation}\label{eq:introaction}
 \frac{B_i(t)}{B_i(0)}=j_h(t)+o(1)
\end{equation}
uniformly throughout the smooth immersed flow as $s_i\downarrow0$.
The actions $0$ in Theorem~\ref{main:B} and $b(s^2)$ in
Corollary~\ref{cor:classes} select different limiting fibers for
immortal flows, yet give the same profile for the normalized waist action.

The neck and exterior paths in Figure~\ref{fig:paths} share endpoints
on the source. Their $\lambda$-integrals differ by $c$ even after loss
of embeddedness. Matching the two actions and evolving the exterior
potential (Propositions~\ref{prop:matching} and~\ref{exterior}) gives
\eqref{eq:introaction}. The same profile governs $a(t)/a(0)$ and
$\|\sff(0)\|_\infty^2/\|\sff(t)\|_\infty^2$. A positive limit gives an
embedded neck, while $uv=|u|^2$ on the waist excludes negative limits.
A sign change at the first zero therefore determines both limiting lifetimes.

We choose $h_r=h_*-r\hext$ by comparing heat kernel averages on
concentric circles. Varying $r>1$ moves the first sign change of
$j_{h_r}$ through all positive times, prescribing the limiting lifetime.
For $0\le r\le1$ the difference stays positive at every finite time,
so both lifetimes diverge as $s\downarrow0$.

For $0\le r<1$ the first odd eigenmode on $\widetilde C_0$ has
positive coefficient in $h_r$. Rescaling at late times shows that
this mode keeps the waist open (Theorem~\ref{thm:immortalneck}).
For fixed $r$ in this range and small $s$ in Theorem~\ref{main:B},
its eigenvalue $\lambda_1$ determines the collapse rate
(Corollary~\ref{cor:rates}).
\[
 \lim_{t\to\infty}t^{-1}\log a(t)=-\lambda_1,\qquad
 \lim_{t\to\infty}t^{-1}\log\|\sff\|_\infty=\lambda_1/2,
 \qquad \|H\|_\infty\longrightarrow0 .
\]

% The nodes link to the relevant statements or sections.
\begin{figure}[!htb]
\centering
\hypertarget{proofmap}{}%
\bookmark[level=3,dest=proofmap]{Figure 1. Outline of the proofs of Theorems A and B}
\begin{tikzpicture}[
  x=1mm,y=-.93mm,
  item/.style={align=center,inner sep=1pt,outer sep=0pt,
    font=\normalfont\linespread{1}\fontsize{10}{12}\selectfont},
  stage/.style={font=\normalfont\small\scshape,text=ink,inner sep=0pt},
  uses/.style={draw=ink!78!black,line width=.53pt,
    -{Stealth[length=1.85mm,width=1.45mm]},shorten <=1.3mm,shorten >=1.3mm}]
\newcommand{\sourcehead}[2]{\hyperref[#1]{\textbf{#2}}}
\newcommand{\secnode}[1]{\sourcehead{#1}{\S\ref*{#1}}}
\newcommand{\theoremnode}[1]{\sourcehead{#1}{Theorem~\ref*{#1}}}

\newcommand{\resultnode}[3]{\sourcehead{#1}{#2~\ref*{#1}}\\#3}
\tikzset{reuse/.style={uses,densely dashed,draw=ink}}
\node[stage] at (0,0) {Geometric construction};
\draw[ink!35] (-74,0)--(-28,0) (28,0)--(74,0);
\node[item] (classes) at (0,10)
  {\secnode{sec:smoothings}\\Nodal smoothings};
\node[item] (genus) at (-51,9)
  {\secnode{sec:genusobstruction}\\Genus obstruction};
\node[item] (tori) at (51,10)
  {\secnode{local}\\Fixed neck, variable exterior};
\node[item] (resultA) at (-51,25)
  {\theoremnode{main:A}\\Indecomposability and\\nonattainment for $g\ge2$};
\node[item] (limits) at (0,24)
  {\secnode{sec:limits}\\Minimizing limits};
\node[item] (fiber) at (51,24)
  {\theoremnode{immortal}\\Action and limiting fiber};
\draw[uses] (classes.east)--(tori.west);
\draw[uses] (classes.south)--(limits.north);
\draw[uses] (limits.west)--(resultA.east);
\draw[uses] (genus.south)--(resultA.north);
\draw[uses] (tori.south)--(fiber.north);

\node[stage] at (-15,34) {Neck geometry and action matching};
\draw[ink!35] (-74,34)--(-51,34) (21,34)--(41,34);
\node[item] (ext) at (51,44)
  {\secnode{sec:exteriorflow}\\Exterior regularity};
\node[item] (ann) at (0,44)
{\secnode{sec:inneraction}\\Neck action via $uv$};
\node[item] (compact) at (-51,44)
  {\secnode{sec:matching}, \sourcehead{lem:sliceaction}{Lemma~\ref*{lem:sliceaction}}\\Exterior compactness};
\node[item] (match) at (-51,59)
  {\resultnode{prop:matching}{Prop.}{Action matching}};
\node[stage] at (0,63) {Heat evolution};
\draw[ink!35] (-23,63)--(-17,63) (17,63)--(23,63);
\node[item] (heat) at (-51,74)
  {\secnode{sec:exteriorheat}, \sourcehead{exterior}{Prop.~\ref*{exterior}}\\Heat evolution};
\node[item] (neck) at (51,74)
  {\resultnode{lem:positive}{Lemma}{Curvature and embeddedness}};
\node[item] (law) at (0,74)
  {\theoremnode{thm:heat}\\Heat law and lifetime bounds\\\hyperref[sec:lifetimeproof]{Proof in \S\ref*{sec:lifetimeproof}}};
\draw[uses] (fiber.south)--(ext.north);
\draw[uses] (ext.west)--(ann.east);
\draw[uses] (ann.west)--(compact.east);
\draw[uses] (compact.south)--(match.north);
\draw[uses] (match.south)--(heat.north);
\draw[uses] (match.east)--(law.north west);
\draw[uses] (ann.south east)--(neck.north west);
\draw[uses] (ext.south)--(neck.north);
\draw[uses] (heat.east)--(law.west);
\draw[uses] (neck.west)--(law.east);

\node[stage] at (36,86) {Finite and infinite lifetimes};
\draw[ink!35] (4,86)--(7,86) (65,86)--(74,86);
\node[item] (profiles) at (51,96)
  {\secnode{sec:prescribe}\\Choice of heat profiles};
\node[item] (times) at (0,96)
  {\sourcehead{tab:profiles}{Table~\ref*{tab:profiles}}\\Limiting lifetimes};
\node[item] (mode) at (-51,96)
  {\secnode{sec:iteration}, \sourcehead{prop:latemode}{Prop.~\ref*{prop:latemode}}\\First odd eigenmode};
\node[item] (immortal) at (-51,110)
  {\theoremnode{thm:immortalneck}\\Immortality for $0\le r<1$};
\node[item] (critical) at (0,110)
  {\hyperref[main:B]{$r=1$}\\$T_{\mathrm{emb}}\to\infty$ as $s\downarrow0$};
\node[item] (finite) at (51,110)
  {\hyperref[sec:proofB]{$r>1$}\\Finite-time singularity};
\node[item] (rates) at (-51,127)
  {\resultnode{cor:rates}{Cor.}{Collapse rates for $c=0$}};
\node[item] (resultB) at (0,127)
  {\theoremnode{main:B}\\Different lifetimes in one\\Hamiltonian class};
\draw[uses] (law.south)--(times.north);
\draw[uses] (profiles.west)--(times.east);
\draw[uses] (law.south west)--(mode.north east);
\draw[reuse] (heat.south)--node[midway,left=3pt,align=center,text=ink,
 font=\normalfont\small\itshape,inner sep=1pt]{Rescale at\\late times}(mode.north);
\draw[uses,shorten <=.85mm,shorten >=.85mm] (times.south)--(critical.north);
\draw[uses] (times.south east)--(finite.north west);
\draw[uses,shorten <=.85mm,shorten >=.85mm] (mode.south)--(immortal.north);
\draw[uses,rounded corners=1.8mm] (mode.west)--(-74,96)|-(rates.west);
\draw[uses] (immortal.south)--(rates.north);
\draw[uses] (immortal.south east)--(resultB.north west);
\draw[uses] (critical.south)--(resultB.north);
\draw[uses,rounded corners=2mm] (finite.south)|-(resultB.east);
\end{tikzpicture}
\caption[Outline of the proofs of Theorems A and B]{Outline of the proofs
of Theorems~\ref{main:A} and~\ref{main:B} and Corollary~\ref{cor:rates}.
The dashed arrow marks the reuse of Proposition~\ref{exterior} at late
times. Both lifetimes diverge as $(s,r)\to(0,1)$. At $r=1$ immortality
for fixed small $s$ remains open.}\label{fig:dependencies}
\end{figure}

\par\medskip
\begin{samepage}
\noindent\textbf{AI usage statement.}
The authors first obtained a special case of Theorem~\ref{main:A} with the
assistance of ChatGPT 6.3 Astra. Through a series of discussions with AI,
the results and arguments gradually developed into their present form.
AI was extensively involved in the exploration of mathematical ideas,
the development of proofs, and the preparation of the manuscript.
The authors have subsequently revised parts of the manuscript.

\smallskip
\noindent\textbf{A note on the present version.}
In view of the recent appearance of Yang's related work~\cite{Yang},
we have decided to make our results publicly available at this stage.
The authors have not yet completed an independent verification of all
the arguments. We are committed to completing this verification and to
correcting any errors that may be found in subsequent versions.
\par
\end{samepage}

\section{Nodal smoothings and Hamiltonian isotopy classes}\label{sec:genus}

On a hyperk\"ahler K3 surface $(X,g_X,I,J,K)$ with $IJ=K$,
write $\omega_A=g_X(A\,\cdot,\cdot)$ and set
\[
 \Omega_I=\omega_J+\ii\omega_K,\qquad
 \omega=\omega_J,\qquad \Omega=\omega_I-\ii\omega_K .
\]
By Wirtinger's inequality, the phase-zero special Lagrangians
for $(\omega,\Omega)$ are precisely the smooth $I$-holomorphic
curves. After excluding decompositions for $g\ge2$ we treat both
theorems together.

\subsection{Periods and the genus of a summand}\label{sec:genusobstruction}
Fix $g\ge2$ and take a very general primitively polarized K3
surface $(X,I,f)$ with $f^2=2g-2$. We identify homology and
cohomology by duality. Then $\operatorname{Pic}(X,I)=\Z f$,
$|f|$ is base point free and its locus of irreducible curves with
one ordinary node and no other singularities is nonempty of
dimension $g-1$ \cite[\S1.1 and Theorem~1.1]{CD}.

Take the Ricci-flat metric in $f$ \cite{Yau}. By the integral
$(1,1)$ theorem, $\int_b\Omega_I\ne0$ for every integral class
$b\notin\Z f$. Each excludes only two phases of $\Omega_I$, so
by countability we may arrange that
\begin{equation}\label{eq:genuskernel}
 \{b\in H_2(X,\Z):\langle[\omega_J],b\rangle=0\}=\Z f .
\end{equation}
In this normalization $Z(f)=\int_f\omega_I=2g-2$.

\begin{lemma}\label{lem:genusbound}
Every nonempty closed embedded graded Lagrangian in $(X,\omega_J)$
is connected and has genus $1+(g-1)k^2$ for some nonzero integer $k$.
\end{lemma}
\begin{proof}
Each component $A$ represents $kf$ by \eqref{eq:genuskernel}.
Since $J$ identifies tangent and normal bundles with opposite
orientations, $-\chi(A)=[A]^2=(2g-2)k^2$. If $k=0$, then $A$
is a null-homologous Maslov-zero torus, contrary to
Entov--Verbitsky \cite[Theorem~1.1]{EV}. Distinct components
would have nonzero intersection number.
\end{proof}

Resolving a transverse intersection replaces two disks by an
annulus. Surgery along a clean circle preserves Euler characteristic.
For summands $A_1,A_2$ meeting in $m$ points and any number of clean circles,
\[
 \chi(A_1\#A_2)=\chi(A_1)+\chi(A_2)-2m\le4-4g<2-2g,
\]
excluding every decomposition in genus $g$.

\subsection{Fixing the actions of a smoothing}\label{sec:smoothings}
For each irreducible $D_0\in|f|$ with just one node $p$ and no
other singularities, a general member avoids $p$ and meets $D_0$
transversely in $2g-2$ points by Bertini. Their pencil has a Morse
critical point at $p$ since its parameter is a local equation of
$D_0$ divided by a unit.

Write $D_z$ for the nearby smooth curves of this pencil or, for
$g=1$, of the elliptic fibration in Section~\ref{local}. We drop
\eqref{eq:genuskernel}.

Let $\nu:S\to D_0$ be the normalization, with $q_1,q_2$ over $p$.
A triangulation of $(X,D_0)$ gives a regular neighborhood $V$
retracting onto $D_0$. By properness it contains all nearby
curves. Identifying $q_1,q_2$ adds one generator to $H_1(S)$,
the image $\ell_0$ of a path from $q_2$ to $q_1$. Thus over $\Z$,
\begin{equation}\label{eq:localhomology}
 H_2(V)=\Z[D_0],\qquad
 H_1(V)=\nu_* H_1(S)\oplus\Z[\ell_0]\simeq\Z^{2g-1}.
\end{equation}
Any closed one-form on $S$ vanishing near $q_1,q_2$ extends to
a closed form on a smaller $V$ vanishing near $p$. Pull it back
by a tubular projection off the node and glue to zero on a bidisk,
choosing the overlap where the form vanishes.

In holomorphic Darboux coordinates for $\Omega_I$, apply Vey's
isochore Morse lemma \cite[Theorem~2.4]{Garay} to the local fibration
parameter at $p$. After a biholomorphic change of parameter we have
$uv=z$ and $\Omega_I=\dd u\wedge\dd v$. Label the branches $v=0$
and $u=0$ by $q_1$ and $q_2$, respectively. In the real example
of Section~\ref{local} we choose these coordinates compatibly with the reflection.
Since $\nu^*\Omega_I=0$, \eqref{eq:localhomology} gives a
primitive $\Lambda$ of $\Omega_I$ on $V$. By adding an exact
form we may arrange that $\Lambda=\tfrac12(u\,\dd v-v\,\dd u)$
on a smaller bidisk. Now $\nu^*\Lambda$ is closed and vanishes
near $q_1,q_2$. Subtracting its closed extension from $\Lambda$
ensures $\nu^*\Lambda=0$ and preserves the formula near $p$.

The actions are the periods of $\lambda=\Real\Lambda$. Orient
the meridian $\gamma_z$ at $|u|=|z|^{1/2}$ by increasing $\arg u$.
We also call this circle the waist of the neck. Then
\begin{equation}\label{eq:nodalaction}
 \Lambda|_{uv=z}=-z\,\frac{\dd u}{u},\qquad
 \int_{\gamma_z}\Lambda=-2\pi\ii z,\qquad
 \int_{\gamma_z}\lambda=2\pi\Imag z .
\end{equation}

Outside a bidisk of radius $d$ the family is a proper submersion,
also on the boundary. For the pencil use the incidence family
to include all $2g-2$ base points. By Ehresmann's fibration theorem
for manifolds with boundary, the exteriors form a smooth bundle,
trivial over the parameter disk. Its fibers are connected surfaces of
genus $g-1$ with two boundary circles, so $\gamma_z$ is nonseparating.
This explains the topology of the neck. The exclusion of \emph{all}
graded connect-sum decompositions in genus $g\ge2$ uses the genus
bound of Lemma~\ref{lem:genusbound}.

Choose $\ell_0$ along the positive real axes near its ends.
Transport a handle basis and the exterior part of $\ell_0$, now running from $(z/d,d)$
to $(d,z/d)$, closing the arc through the neck to obtain $\ell_z$.
Together with $\gamma_z$ they give a basis of $H_1(D_z,\Z)$.
In $V$, $\gamma_z$ bounds and the remaining cycles give \eqref{eq:localhomology}.

For real $s\ne0$ the meridian action vanishes. Let $P(s)$ list the
remaining actions with $\ell_s$ last. The exterior integrals are smooth
and vanish at zero since $\nu^*\lambda=0$. Only the closing arc adds
$s\log(d^2/|s|)$ by \eqref{eq:nodalaction}. Thus
$P(s)=s\log(1/|s|)e_{2g-1}+sA(s)$ with $A$ smooth across zero.

\begin{lemma}\label{lem:fixedactions}
For small $s>0$ and $c\in\R^{2g-1}$ near zero there is a smooth
family of embedded Lagrangians $N_{s,c}$ with actions $(0,c)$,
agreeing with $D_s$ near $p$, such that
\[
 N_{s,P(s)}=D_s,\qquad N_{s,c}\hsim N_{r,c}
 \quad(s,r>0\text{ small}).
\]
The angles of $N_{s,0}$ tend uniformly to zero as $s\downarrow0$.
\end{lemma}
\begin{proof}
Choose closed one-forms $\eta_j$ dual to \eqref{eq:localhomology}, made zero
near $p$ by exact changes. For small $x$ let $\Psi_x$ be the time-one
map of the field defined by $\iota_{Y_x}\omega=\eta_x:=\sum_jx_j\eta_j$ on a smaller fixed
neighborhood of $D_0$. It fixes the neck and preserves $\omega$ and
$\eta_x$ by Cartan's formula, which also gives
$\Psi_x^*\lambda-\lambda=\eta_x$ modulo exact forms.
Thus $N_{s,c}:=\Psi_{c-P(s)}(D_s)$ has actions $(0,c)$ and $N_{s,P(s)}=D_s$.

At fixed $c$ these constant periods make the isotopy exact, since
its variation form represents $\partial_s[F_s^*\lambda]$ for any
smooth parametrization $F_s$. It therefore extends to an ambient
Hamiltonian isotopy on each compact parameter interval
\cite[Lemma~2.11]{Sol}. As $\Psi_{-P(s)}\to\mathrm{id}$ smoothly and
$D_s$ has phase zero, the angles of $N_{s,0}$ tend uniformly to zero and $N_{s,0}\to D_0$
in Hausdorff distance, smoothly with multiplicity one and complex
orientation off $p$.
\end{proof}

For $c=0$ calibration \cite{HL} gives a minimizing family in
one Hamiltonian class $\HH_{D_0}$,
\[
 Z([D_0])\le\Area(N_{s,0})
 \le Z([D_0])\sec\norm{\theta_{N_{s,0}}}_\infty
 \longrightarrow Z([D_0]).
\]
We will also need an approximation in the opposite direction. To
compare a smooth member of $\HH_{D_0}$ with the singular curve $D_0$,
keep the neck size $s$ fixed and let the prescribed actions tend to
zero through $P(r)$. Lemma~\ref{lem:fixedactions} gives, as $r\downarrow0$,
\begin{equation}\label{eq:genusapprox}
 N_{s,P(r)}\hsim D_r,\qquad N_{s,P(r)}\longrightarrow N_{s,0}
 \quad\text{in }C^\infty .
\end{equation}

\subsection{Negative intersections and limits of minimizing sequences}\label{sec:limits}

Let $D$ be a smooth compact connected $I$-holomorphic curve with
Hamiltonian class $\HH_D$, or a nodal curve $D_0$ with the class
constructed above. Write $g$ for its arithmetic genus.

Let $T_i$ be the currents of closed oriented immersed surfaces of
uniformly bounded area, with area measures $\mu_i$ counted with multiplicity.
Suppose $\mu_i(X)-T_i(\omega_I)\to0$. By compactness \cite{Fed} we may
pass to any subsequential current limit $T$, an integral cycle. Since
\[
 T(\omega_I)\le\|T\|(X)\le\liminf_i\mu_i(X)=T(\omega_I),
\]
$T$ is calibrated, hence a positive holomorphic cycle by King's theorem
\cite[Theorem~5.2.1]{King}. The positive measures
$\mu_i-T_i(\,\cdot\,\omega_I)$ have vanishing mass, so
$\mu_i\rightharpoonup\|T\|$ along the same subsequence.

For minimizing sequences in $\HH_D$, negative intersections with small
Hamiltonian translates of $D$ will force $\|T\|(D)>0$.
\begin{lemma}\label{lem:intersections}
If $L\in\HH_D$ avoids the singular set of $D$ and meets $D$
transversely, then $L$ and $D$ have at least $2g+2$ intersections,
at least two of them negative. The same bounds hold for any two
transverse members of $\HH_D$.
\end{lemma}
\begin{proof}
For smooth $D$ reduce by a Hamiltonian diffeomorphism to $D,\phi(D)$, with $\phi$ Hamiltonian.
For $J_\beta=\cos\beta\,J+\sin\beta\,K$ the $I$-holomorphic curve $D$
is Lagrangian for $\omega_\beta=\Real(e^{-\ii\beta}\Omega_I)$.
Use the same Hamiltonian with $\omega_\beta$ to obtain $\phi_\beta$.
Smooth dependence preserves the transverse count for small $\beta$. Outside a countable set there are no nonconstant
$J_\beta$-holomorphic spheres in $X$ or disks with boundary on $D$
\cite[Theorem~1.6]{SV}. With infinite bubbling threshold, Chekanov's
bound \cite{Ch}, \cite[Theorem~1.1 and Remark~1.2]{Albers} gives
at least $\sum_i b_i(D;\Z/2)=2g+2$ intersections. The signed count
$[D]^2=2g-2$ forces at least two negative signs.

For nodal $D_0$, fix small $s>0$ and replace each $\Phi(N_{s,0})$
by $\Phi(N_{s,P(r)})\in\HH_{D_r}$ using \eqref{eq:genusapprox}, and
$D_0$ itself, if present, by $D_r$. As $r\downarrow0$ both members
converge smoothly near every intersection. When $D_0$ occurs, the other member avoids $p$ and $D_r\to D_0$
smoothly with multiplicity one off $p$.
Compactness and transversality therefore preserve both counts.
\end{proof}

We adapt Arnold's intersection averaging method as presented by
Li \cite[\S2.3, Propositions~2.5--2.6]{LiQ}. At negative intersections
with Hamiltonian translates of $D$, the calibration defect controls
the Jacobian up to a quadratic error.

\begin{lemma}[Mass near the curve]\label{lem:tubemass}
Write $U_r=\{y:\dist_X(y,D)\le r\}$. There are constants $c_0,r_0>0$
such that for every $L\in\HH_D$ with area measure $\mu_L$ and
$0<r<r_0$,
\begin{equation}\label{eq:tubemass}
 \mu_L(U_r)+\frac{\Area(L)-Z([D])}{r^2}\ge c_0 .
\end{equation}
\end{lemma}
\begin{proof}
Let $\nu:S\to D$ be the normalization. Fix $m$ Hamiltonian vector
fields spanning $TX$ along $D$.
Let $\Phi_a$ be the time-one map of their linear combination with
coefficients $a\in\R^m$. Then $\Psi(a,z)=\Phi_a(\nu(z))$ is
submersive in $a$ near zero. Take $a\in B=B_{\kappa r}(0)$ with
$\kappa>0$ fixed so small that $\Phi_a$ moves points by at most $r$.
By Sard's theorem almost every $\Phi_a(D)$ meets $L$ transversely
away from its singular set and has no singular point on $L$.
Lemma~\ref{lem:intersections} applied to $D$ and $\Phi_a^{-1}(L)$ gives
$n_-(a)\ge2$ negative intersections.

Since $\nu$ is an immersion, locally choose two parameters $b$ of
$a=(b,c)$ so that $(D_z\Psi,D_b\Psi)$ is invertible. Solve
$\Psi(a,z)=y$ for $(z,b)$ at fixed $c$ in finitely many oriented
charts near $\{0\}\times S$, with determinants bounded away from zero.
For an oriented orthonormal frame $U$ of $T_yL$, wedging the
differentiated equation with the columns of $D_z\Psi$ gives
\[
 \operatorname{Jac}_L b
 =\frac{|\det(D_z\Psi,U)|}{|\det(D_z\Psi,D_b\Psi)|}.
\]

The displaced tangent plane $P$ has angle $\varphi=O(r)$ since
$\|\Phi_a-\mathrm{id}\|_{C^1}=O(r)$ in local charts.
Writing $\Real(e^{-\ii\varphi}\Omega)=\omega_P+\omega_{P^\perp}$
as the sum of the projected area forms gives
\[
 \det(P,U)=\cos(\theta_L-\varphi)-\omega_P(U)\ge\cos(\theta_L-\varphi)-1
 \ge -2(1-\cos\theta_L)-Cr^2 .
\]
Thus $\operatorname{Jac}_L b\le C(1-\cos\theta_L+r^2)$ at negative
intersections since $D_z\Psi$ is bounded. Apply the area formula
\cite{Fed} there to $y\mapsto b$ in each chart, integrate over its
$m-2$ remaining parameters and sum. Since $y\in U_r$,
\[
 2|B|\le\int_B n_-(a)\,\dd a
 \le Cr^{m-2}\int_{U_r}(1-\cos\theta_L+r^2)\,\dd\mu_L .
\]
Dividing by $|B|\asymp r^m$ gives \eqref{eq:tubemass} since
$\int_L(1-\cos\theta_L)\dmu_L=\Area(L)-Z([D])$.
\end{proof}

\begin{lemma}\label{lem:nodalintersection}
Every area-minimizing sequence in $\HH_D$ converges to $D$ as
currents and as area measures. The infimum is attained exactly
when $D$ is smooth. Distinct curves give distinct classes.
\end{lemma}
\begin{proof}
Calibration and, for $D_0$, the family $N_{s,0}$ give infimum $Z([D])$.
For any subsequential current limit $T$, the calibration argument above
gives a positive holomorphic cycle and $\mu_i\rightharpoonup\|T\|$.
As $U_r$ is closed, \eqref{eq:tubemass} gives
$\|T\|(U_r)\ge\limsup_i\mu_i(U_r)\ge c_0$ for each small $r$.
Thus $\|T\|(D)\ge c_0$, forcing the irreducible curve $D$ to be a
component since other components meet it only in finitely many points.
It exhausts the mass, so $T=[D]$. Hence distinct curves give distinct classes, and a constant
minimizing sequence forces its member to equal $D$. Smooth $D$ minimizes
by calibration.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main:A}]
\pdfbookmark[3]{Proof of Theorem \getrefnumber{main:A}}{proof.mainA}%
Fix the surface and phase in \eqref{eq:genuskernel}. Choose one smoothing per curve
in the $(g-1)$-dimensional one-node locus. The Euler characteristic
bound gives \textup{(i)}, Lemma~\ref{lem:fixedactions} gives
\textup{(ii)} with $N_s=N_{s,0}$, and Lemma~\ref{lem:nodalintersection}
gives \textup{(iii)} and uncountably many distinct classes.
\end{proof}

\section{Lagrangian tori with a fixed neck}\label{local}

Let $\pi:(X,I)\to\PP^1$ be a genus-one fibration on a K3 surface
with reduced irreducible fibers, each singular fiber having just one
ordinary node. The primitive fiber class $f$ has square zero.
The regular fibers $C_z$ are special Lagrangian after rotation
\cite{SYZ}, \cite[Lemma~2.2(a)]{LLS}. Fix a nodal fiber $C_0$ with node $p$. Its normalization
$\nu:\widetilde C_0\to C_0$ is an immersion, and we equip the sphere
$\widetilde C_0$ with the induced metric $\nu^*g_X$.

With the neck fixed, the complementary action $c$ selects the Hamiltonian
class and the limiting fiber of an immortal flow (Theorem~\ref{immortal}), while the exterior
potential $h$ governs the waist (Theorem~\ref{thm:heat}).
We impose \eqref{eq:lattice} to verify the Thomas--Yau inequalities
for nonzero summand periods and obtain uniform isoperimetry in
Section~\ref{dynamics}. A reflection exchanging the branches fixes the waist and reduces the
heat equation for odd potentials to a Dirichlet problem on a disk.

\subsection{The complementary action}
Apply Section~\ref{sec:smoothings} with $D_z=C_z$. Set $\pbase=z\circ\pi$
on $U=\pi^{-1}(\{|z|<\e\})\Subset V$. In a bidisk about $p$,
\begin{equation}\label{chart}
 \pbase=uv,\qquad \Omega_I=\dd u\wedge\dd v .
\end{equation}
There are no handle cycles. By \eqref{eq:nodalaction} only real $z\ne0$
give zero meridian action. Set
\begin{equation}\label{eq:actions}
 \int_{\gamma_z}\lambda=2\pi\Imag z,\qquad
 b(s)=\int_{\ell_s}\lambda\quad (s\in\R\setminus\{0\}),\qquad b(0)=0.
\end{equation}
Changing the closing arc adds a multiple of $\gamma_s$ to $\ell_s$,
so $b(s)$ is well defined.

\begin{lemma}\label{actions}
The function $b$ is continuous and strictly increasing near zero, with
\begin{equation}\label{eq:log}
 b(s)=s\log(1/|s|)+O(s).
\end{equation}
For $x\to0$ and $s\to0^+$,
\begin{equation}\label{eq:scale}
 b(x)=O(b(s))\quad\Longrightarrow\quad
 \frac{x}{s}=\frac{b(x)}{b(s)}+o(1).
\end{equation}
\end{lemma}
\begin{proof}
For $g=1$ the focus--focus expansion of $P=b$ in Section~\ref{sec:smoothings}
(cf.~\cite{Vu}) gives \eqref{eq:log} and $b'(s)=\log(1/|s|)+O(1)>0$
for small $s\ne0$. Since $u\log|u|$ extends
continuously to zero, $b(su)/b(s)=u+O_M(1/\log(1/s))$ uniformly on $[-M,M]$.
Take $M$ larger than an upper bound for $|b(x)|/b(s)$. Then
$b(-Ms)<b(x)<b(Ms)$ for small $s$, so $|x/s|\le M$ and \eqref{eq:scale} follows.
\end{proof}

\subsection{The Thomas--Yau inequalities for tori}\label{sec:periods}
For a Lagrangian $L$ in the fiber class $f$, the calibration energy
with respect to $\omega_I=\Real\Omega$ (cf.~Miura and Rupp~\cite{MR})
is given by
\begin{equation}\label{defect}
 E(L)=\Area(L)-A_0=\int_L(1-\cos\theta_L)\dmu_L,
 \qquad A_0=\int_f\omega_I .
\end{equation}
If $\|\theta_L\|_\infty<\pi/2$, then
$A_0\le\Area(L)\le A_0\sec\|\theta_L\|_\infty$.
To compare $\Area(L)$ with the sum of the absolute periods of two
summands, we need a lower bound for each nonzero period.

\begin{lemma}\label{lem:nonzero}
Fix a hyperk\"ahler K3 surface. For each $R>0$, only finitely
many integral homology classes $b$ represented by closed embedded
graded Lagrangians satisfy $|Z(b)|\le R$. In particular, there
is an $\e_X>0$ such that every nonzero period of such a Lagrangian
has modulus at least $\e_X$. The period is always nonzero if
the Lagrangian is connected.
\end{lemma}
\begin{proof}
Identify $b=[B]$ with its harmonic dual and let $b^+$ denote its self-dual part. The three hyperk\"ahler
forms are an orthogonal basis of the self-dual harmonic forms, each
of square $q$. As $b\cdot[\omega_J]=0$ and $b^2=-\chi(B)$ by the
normal bundle calculation in Lemma~\ref{lem:genusbound},
\[
 \|b\|_{L^2}^2=2\|b^+\|_{L^2}^2-b^2=2|Z(b)|^2/q+\chi(B).
\]
Only spheres increase $\chi(B)$. Their intersection matrix $-2\,\mathrm{Id}$
has rank at most $19$ by the K3 signature \cite[Ch.~1]{Huy}.
Thus $\chi(B)\le38$, giving finiteness by lattice discreteness and hence the gap.

For connected $B$ with $Z(b)=0$, we have $b^2\ge-2$, so
\cite[Lemma~2.5]{LLS} for $(X,J,\omega_J,\Omega)$ gives $b=0$.
Then $\chi(B)=0$, contradicting the exclusion of null-homologous
Maslov-zero tori \cite[Theorem~1.1]{EV}.
\end{proof}

If $L\hsim L_1\#L_2$, the orientations induced by the gradings give
\begin{equation}\label{addition}
 [L]=[L_1]+[L_2].
\end{equation}
Indeed, the oriented chains before and after surgery differ by
a cycle supported in disjoint neighborhoods of the intersection
points and circles, each with trivial second homology.

\begin{proposition}[A period criterion for both inequalities]\label{prop:both}
Suppose
\begin{equation}\label{eq:lattice}
 Z(f)=A_0>0,\qquad \Real Z(b)\in A_0\Z
 \quad\text{for all } b\in H_2(X,\Z)\text{ with }\int_b\omega_J=0 .
\end{equation}
Let $L$ be a graded Lagrangian in class $f$ with
$E(L)<\e_X/2$ and $\|\theta_L\|_\infty<\pi/2$, where $\e_X$
is as in Lemma~\ref{lem:nonzero}. Then every decomposition of $L$
with nonzero summand periods satisfies \eqref{eq:ty1} for all
lifts of the phases and \eqref{eq:ty2} with a uniform strict gap.
\end{proposition}
\begin{proof}
By \eqref{addition}, $Z_1+Z_2=A_0$. Each $L_j$ is Lagrangian, so
$\Real Z_j\in A_0\Z$ by \eqref{eq:lattice}. After relabeling,
$\Real Z_1\le0$ and $\Real Z_2\ge A_0$.
Thus every lift of $\arg Z_1$ lies outside $(-\pi/2,\pi/2)$,
which contains the range of $\theta_L$. This gives \eqref{eq:ty1}.
For \eqref{eq:ty2}, Lemma~\ref{lem:nonzero} gives
\[
 |Z_1|+|Z_2|\ge \e_X+A_0>\Area(L)+\e_X/2 .\qedhere
\]
\end{proof}

\subsection{A real elliptic K3 surface}
We now realize \eqref{eq:lattice} on an elliptic K3 surface with a
reflection exchanging the branches at the node.

\begin{lemma}\label{lem:periods}
There is an elliptic K3 surface with a section, only irreducible
one-node singular fibers and a hyperk\"ahler metric satisfying
\eqref{eq:lattice} with $A_0=1$. The fibration admits an isometric
$I$-antiholomorphic involution $\sigma$ with
$\sigma^*\Omega_I=-\overline{\Omega_I}$ that exchanges the
branches of a nodal fiber and fixes a smooth point of that fiber.
\end{lemma}
\begin{proof}
Start with $y^2=x^3-3x-r^{12}$ on the affine $r$-line.
Homogenize the two Weierstrass coefficients to degrees $8$ and
$12$. The discriminant is a nonzero multiple of $r^{24}-4$
and does not vanish at infinity. Its simple zeros give a smooth
total space with only irreducible nodal cubics as singular
fibers. The fundamental line bundle is $\mathcal O_{\PP^1}(2)$,
so this is an elliptic K3 surface \cite[\S2.3, Definition~2.4 and Remark~2.5]{AB}.

Let $\Sigma_0$ be the section at infinity and put $k=\Sigma_0+3f$.
Since $\Sigma_0^2=-2$ and $\Sigma_0\cdot f=1$, we have $k^2=4$
and $k\cdot\Sigma_0=k\cdot f=1$. Every other horizontal irreducible
curve meets $f$ positively and $\Sigma_0$ nonnegatively. As all
fibers are irreducible, $k$ is ample by Nakai--Moishezon.
Take the Ricci-flat metric in $k$. Then $Z(f)=1$ and
$\Real Z(b)=k\cdot b\in\Z$ for every integral class $b$.

Complex conjugation $\sigma$ preserves the section and a real
fiber but reverses both complex orientations. Thus $\sigma^*k=-k$,
and uniqueness gives $-\sigma^*\omega_I=\omega_I$ \cite{Yau}.
Choose the phase of $\Omega_I$ so that
$\sigma^*\Omega_I=-\overline{\Omega_I}$. At either real root of
$r^{12}=2$ the fiber is $y^2=(x+1)^2(x-2)$. Conjugation exchanges
the branches at the node and fixes the smooth point at infinity.
\end{proof}

To adapt \eqref{chart} to $\sigma$, write $\psi^\sigma=\overline{\psi\circ\sigma}$,
$u'=v^\sigma$, $v'=u^\sigma$. Then $\dd u'\wedge\dd v'=\Omega_I$ and
$u'v'=z^\sigma$ depends only on $z$ since $\sigma$ covers conjugation.
The branches are exchanged, so $u'=au$ for a holomorphic unit $a$.
Thus $\int_{\gamma_z}\dd u'/u'=\int_{\gamma_z}\dd u/u=2\pi\ii$.
The primitives $-v\,\dd u$ and $-v'\,\dd u'$ differ by an exact form on
the bidisk. Comparing periods as in \eqref{eq:nodalaction} gives
$-2\pi\ii z=-2\pi\ii u'v'$, so $v'=v/a$ and $a^\sigma=v/v'=a$.
If $a(p)<0$, replacing $(u,v,z)$ by $(v,-u,-z)$ changes $a$ to $-1/a$
and reverses both the meridian orientation and the sign of $z$.

The holomorphic square root $\beta$ of $a$ with $\beta(p)>0$ satisfies
$\beta^\sigma=\beta$ by uniqueness. Put $\tilde u=\beta u$, $\tilde v=v/\beta$.
Then $\tilde u^\sigma=\tilde v$ and $\tilde u\tilde v=z$. Wedging
$2\,\dd\log\tilde u=\dd\log u+\dd\log u'$ with $\dd z$ gives
$\dd\tilde u\wedge\dd\tilde v=\Omega_I$ off $u=0$, hence everywhere.
Dropping tildes, we obtain
\begin{equation}\label{eq:realchart}
 \sigma(u,v)=(\bar v,\bar u).
\end{equation}
Thus $z=|u|^2$ on the real locus. In this chart label $v=0,u=0$ by
$q_1,q_2$, respectively, and fix the cycles and $\Lambda$ as in Section~\ref{sec:smoothings}.

\subsection{Varying the exterior at fixed action}\label{sec:translate}
The involution $\sigma$ lifts to an antiholomorphic involution $\iota$
of $\widetilde C_0$ exchanging $q_1,q_2$. Its fixed set is a circle
since it fixes a point by Lemma~\ref{lem:periods}. Let $D_+$ be the
complementary disk containing $q_1$. Call a smooth $h$ \emph{admissible}
if $h\circ\iota=-h$ and $h=1/2$ near $q_1$, hence $-1/2$ near $q_2$.

Fix a smooth $h_*$ with these values near $q_1,q_2$.
After shrinking $U$, Section~\ref{sec:smoothings} gives a form
$\eta_*$ on $U$ vanishing near $p$ with
\begin{equation}\label{normalization}
 \dd\eta_*=0,\qquad \nu^*\eta_*=\dd h_*,\qquad
 \int_{\ell_0}\eta_*=h_*(q_1)-h_*(q_2)=1 .
\end{equation}
Thus $\dd h_*$ is exact on $\widetilde C_0$ but nonzero in $H^1(\widetilde C_0,\{q_1,q_2\})$.

Let $\Psi_t$ be the flow of $Y$ with $\iota_Y\omega=\eta_*$. For
$\chi\in C_c^\infty(U\setminus\{p\})$ set
\begin{equation}\label{eq:translation}
 N_{s,c}=\Psi_{c-b(s)}(C_s),\qquad
 M_{s,c}(\chi)=\Phi^\chi_{b(s)-c}(N_{s,c}).
\end{equation}
By Lemma~\ref{lem:fixedactions} with $\eta_1=\eta_*$, $N_{s,c}$ has actions $(0,c)$
and its Hamiltonian class depends only on $c$. The Hamiltonian map
preserves both actions since it changes $\lambda$ by an exact form.
Thus $\lambda_c=\lambda-c\eta_*$ is exact on $M_{s,c}(\chi)$. Write $\HH$ for the class at $c=0$.

For symmetric data take $h_*$ admissible and nonnegative on $D_+$.
Replace $\eta_*$ by its odd part, preserving \eqref{normalization},
and take $\chi$ odd under $\sigma$. Both flows commute with $\sigma$
since $\sigma^*\omega=-\omega$. For $c=o(b(s))$ the limiting initial
potential is $h=h_*+\nu^*\chi$ (Section~\ref{sec:lifetimeproof}).
Every admissible $h$ arises by extending $h-h_*$ via tubular projection
and cutoff away from $p$, then taking the odd part.

For $h_*,\hext$ as in Section~\ref{sec:prescribe}, choose $\chi$ odd with
$\nu^*\chi=-\hext$. Then $r\chi$ gives $h_r=h_*-r\hext$ and the two families
$M_s^r=M_{s,0}(r\chi)$ and $L_s^r=M_{s,b(s^2)}(r\chi)$ of
Theorem~\ref{main:B} and Corollary~\ref{cor:classes} (Figure~\ref{fig:exterior}).

\begin{figure}[!htb]
\centering
\definecolor{torusblue}{HTML}{0F5BA1}
\definecolor{torustint}{HTML}{EAF3FB}
\definecolor{waistred}{HTML}{BC4028}
\definecolor{patchgold}{HTML}{925510}
\begin{tikzpicture}[
  x=.78cm,y=.82cm,line cap=round,line join=round,text=ink,
  font=\small,>={Stealth[length=1.55mm,width=1.2mm]},
  edge/.style={draw=torusblue,line width=.74pt},
  old/.style={draw=black!65,line width=.54pt,dash pattern=on 2.6pt off 2pt},
  region/.style={draw=patchgold,line width=.78pt,dash pattern=on 0pt off 2.3pt},
  link/.style={draw=ink,line width=.53pt}]
% The two outlines coincide outside the reflected exterior patches.
\def\basearc{..controls (3.04,.54) and (3.14,.28)..(3.14,0)
  ..controls (3.14,-.28) and (3.04,-.54)..(2.80,-.80)}
\def\movedarc{..controls (3.04,.54) and (3.58,.46)..(3.58,0)
  ..controls (3.58,-.46) and (3.04,-.54)..(2.80,-.80)}
\foreach \centerx/\moved in {-4.84/0,4.84/1}{
 \begin{scope}[shift={(\centerx,0)}]
 \ifnum\moved=0 \let\sidearc\basearc \else \let\sidearc\movedarc \fi
 \def\outer{(0,1.77)..controls (1.28,1.77) and (2.24,1.407)..(2.80,.80)
   \sidearc
   ..controls (2.32,-1.32) and (1.93,-1.78)..(1.36,-1.78)
   ..controls (.85,-1.78) and (.58,-1.44)..(0,-1.44)}
 \def\lip{(0,-1.00)..controls (.72,-1.00) and (1.80,-.47)..(2.12,.22)}
 \def\inner{(1.924,-.07)..controls (1.54,.39) and (.96,.62)..(0,.62)}
 \foreach \side in {-1,1}{
  \begin{scope}[xscale=\side]
   \fill[torustint] \outer -- (0,-1.00)
     ..controls (.64,-1.00) and (1.45,-.58)..\inner --cycle;
   \fill[patchgold!12] (2.68,0) ellipse[x radius=1.18,y radius=1.22];
   \draw[edge] \outer;
   \draw[edge] \lip;
   \draw[edge] \inner;
   \ifnum\moved=1
    \draw[old] (2.80,.80) \basearc;
    \draw[->,link] (3.19,0)--(3.52,0);
   \fi
   \draw[region] (2.68,0) ellipse[x radius=1.18,y radius=1.22];
  \end{scope}}
 \draw[waistred,line width=.78pt,dash pattern=on 1.45pt off 1.7pt]
   (0,-1.00) arc[start angle=90,end angle=270,x radius=.11,y radius=.22];
 \draw[waistred,line width=1pt] (0,-1.44)
   arc[start angle=-90,end angle=90,x radius=.11,y radius=.22];
 \draw[<->,link] (-1.35,-.13)--(1.35,-.13)
    node[midway,fill=white,inner sep=2pt] {$\sigma$};
 \ifnum\moved=0
  \node at (0,-2.16) {$M_s^0$};
 \else
  \node at (0,-2.16) {$M_s^r$};
 \fi
 \end{scope}}
\draw[->,link] (-.78,0)--(.78,0) node[midway,above=4pt] {$\Phi^\chi_{r b(s)}$};
\end{tikzpicture}
\caption{For the $\hext$ of Appendix~\ref{app:ratio}, we choose $\chi$
supported in the two dotted regions exchanged by $\sigma$.
Since $\chi\circ\sigma=-\chi$ and $\sigma^*\omega=-\omega$, the flow
commutes with $\sigma$. Both tori agree with $C_s$ near the red waist.
Gray dashed arcs show the original contour.}\label{fig:exterior}
\end{figure}

On the exterior $\theta,H$ depend smoothly on $(s,c-b(s))$ and vanish at $c=b(s)$. Hence
\begin{equation}\label{eq:initial}
 \|\theta_{M_{s,c}(\chi)}\|_\infty+\|H_{M_{s,c}(\chi)}\|_\infty
 \le C|c-b(s)|.
\end{equation}
This bound is uniform for $\chi$ bounded in $C^\infty$ with
support in a common compact subset of $U\setminus\{p\}$.

The area bound in Section~\ref{sec:periods} and \eqref{eq:initial}
give $E(M_{s,c}(\chi))=O(|c-b(s)|^2)$.
For small $s$ and $|c|$, Proposition~\ref{prop:both} now gives both
Thomas--Yau inequalities for every decomposition with nonzero
summand periods.
As $s\downarrow0$ and $c\to0$, the tori converge to $C_0$
in Hausdorff distance and smoothly away from~$p$, uniformly
under the same bounds on $\chi$.

In $\HH$, Lemma~\ref{lem:nodalintersection} gives convergence of every
minimizing sequence to $C_0$ and nonattainment of the infimum $A_0$.
For fixed $\chi$, the tori $M_{s,0}(\chi)$ form such a minimizing family.

\section{Conservation of action and the limiting fiber}\label{dynamics}

Which fiber does an immortal flow from $M_{s,c}(\chi)$ approach?
The flow may remain smooth as an immersion after losing embeddedness.
Lemma~\ref{lem:nodalintersection} concerns embedded representatives,
so it no longer applies directly. The action $c$ is still conserved
on the source torus as long as the image stays in $U$. We first
show that the image stays there throughout the smooth flow.

We assume the period condition \eqref{eq:lattice} with $A_0=Z(f)$.
It follows from \eqref{eq:genuskernel} in Theorem~\ref{main:A} and from
Lemma~\ref{lem:periods} in Theorem~\ref{main:B}. This condition prevents
a short curve on the source from separating two regions of
substantial area. The resulting Poincar\'e inequality forces exponential
decay of the calibration energy. A lower bound for the area of small balls
then converts this decay into a displacement estimate for immersions.

\subsection{An isoperimetric inequality from the periods}
Let $F:M\to X$
be a Lagrangian immersion of a closed connected oriented surface with
\begin{equation}\label{almost}
 F_*[M]=f,\qquad F^*\omega_I=\cos\theta\dmu_M,\qquad
 \cos\theta\ge\alpha>0 .
\end{equation}
We give $M$ the induced metric and write $\mu_F=F_\#\mu_M$
for area counted with multiplicity. Constants may depend on $\alpha$
and the fixed data $(X,g_X,I,J,K,f)$.

For $P=\varphi+\ii\psi$ on an open subset of $M$ put
$\mathcal D P=*\dd\varphi-\dd\psi$, with $*\dd x=\dd y$ in oriented
conformal coordinates. In any oriented orthonormal frame $X_1,X_2$,
$|\mathcal D P|=|\dd P(X_1)+\ii\dd P(X_2)|$.

\begin{proposition}[Uniform isoperimetry]\label{iso}
Under \eqref{almost}, every smooth domain $V\subset M$ satisfies
\begin{equation}\label{isoper}
 \min\{|V|,|M\setminus V|\}\le C\,\operatorname{length}(\partial V)^2 .
\end{equation}
For smooth $P:M\to\C$ we have
$\sup_{x,y\in M}|P(x)-P(y)|\le C\|\mathcal D P\|_\infty$.
If $|V|\le |M|/2$ and $P:\overline V\to\C$ is smooth, then
\[
 \max_{\overline V}|P|\le\max_{\partial V}|P|
       +C|V|^{1/2}\|\mathcal D P\|_{L^\infty(V)} .
\]
The intrinsic diameter of $M$ is uniformly bounded and the first
positive eigenvalue of $-\Delta_M$ is bounded away from zero.
There are $\eta,r_0>0$ such that
\begin{equation}\label{eq:balls}
 \mu_F(B_X(F(x),r))\ge |B_M(x,r)|\ge\eta r^2
 \qquad (x\in M,\ 0<r\le r_0).
\end{equation}
\end{proposition}

\begin{proof}
Set $a(V)=\int_V F^*\omega_I$ and $\ell=\operatorname{length}(\partial V)$.
For small $\ell$, cone the image of each boundary loop of length
$\ell_j$ to one of its points in a normal chart. The caps have total area
at most $C\sum_j\ell_j^2\le C\ell^2$ (cf.\
\cite[Lemma~3.10]{NevesSurvey}, \cite[Lemma~5.10]{Li}).
The capped cycle represents one of finitely many classes $b$,
since its mass is at most $A_0/\alpha+C\ell^2$ and hence bounds
its pairings with a fixed integral cohomology basis. As $F^*\omega_J=0$,
we have $|\int_b\omega_J|\le C\ell^2$. Finiteness forces this period
to vanish for small $\ell$, so \eqref{eq:lattice} gives $\int_b\omega_I\in A_0\Z$.
Since $0\le a(V)\le a(M)=A_0$ and
$\omega_I$ has comass one,
\[
 \alpha\min\{|V|,|M\setminus V|\}
 \le\min\{a(V),A_0-a(V)\}
 =\dist(a(V),A_0\Z)\le C\ell^2 .
\]
For larger $\ell$ use $|M|\le A_0/\alpha$. Thus \eqref{isoper} bounds the
Cheeger constant from below, giving the eigenvalue estimate \cite{Cheeger}.

For $W=M$ or $V$ put $A=\|\mathcal D P\|_{L^\infty(W)}$ and
$m(s)=|\{x\in W:\varphi(x)>s\}|$. Take $m(t)\le |M|/2$ with
$t\ge\max_{\partial W}\varphi$ if $\partial W\ne\varnothing$.
At regular levels $s>t$ of length $L$, coarea, Cauchy--Schwarz and Stokes give
\[
 L^2\le -m'(s)\int_{\varphi=s}|\nabla\varphi|\,\dd\ell
 =-m'(s)\left|\int_{\partial\{\varphi>s\}}\mathcal D P\right|
 \le AL(-m'(s)).
\]
By \eqref{isoper}, $1\le-CA(\sqrt m)'$ almost everywhere on
$(t,\sup_W\varphi)$. Hence $\sup_W\varphi-t\le CA\sqrt{m(t)}$
by monotonicity. Rotations of $P$ preserve $A$. On $M$ apply this
bound to both signs of each rotated real part at a median, using
$|M|\le A_0/\alpha$. On $V$ take $t=\max_{\partial V}|P|$ and
rotate so that $\max_{\overline V}\varphi=\max_{\overline V}|P|$.

Apply the oscillation and superlevel bounds to smooth approximations of $-\dist_M(x,\cdot)$
with uniform error $\epsilon$ and gradient at most two, obtained by
local mollification and a partition of unity. The oscillation bound
gives the diameter bound. If $|B_M(x,r)|\le |M|/2$, take $t=-r+\epsilon$
so that the superlevel set lies in $B_M(x,r)$. Letting $\epsilon\downarrow0$
gives $r\le C|B_M(x,r)|^{1/2}$. Otherwise $|B_M(x,r)|\ge A_0/2$.
Since $F(B_M(x,r))\subset B_X(F(x),r)$, we obtain \eqref{eq:balls}.
\end{proof}

\subsection{Energy decay and displacement}
For a graded Lagrangian flow $\partial_t F_t=H_t$ on $[0,T)$ put
$L_t=F_t(M)$, $g_t=F_t^*g_X$ and $E(t)=E(F_t)$ as in
\eqref{defect}. Write $\Delta_{L_t}$ for the Laplacian of $g_t$, $\sff$
for the second fundamental form and $\dHaus$ for Hausdorff distance.
Under \eqref{almost}, the measure $\mu_t^I=(F_t)_\#(\cos\theta_t\,\mu_{g_t})$
has mass $A_0$ and satisfies $\alpha\mu_{F_t}\le\mu_t^I\le\mu_{F_t}$.

\begin{lemma}\label{lem:displacement}
If \eqref{almost} holds throughout with fixed $\alpha>0$, there are
uniform $\kappa,C,C'>0$ such that $E(t)\le E(0)e^{-\kappa t}$ and,
for $0\le a<b<T$,
\begin{equation}\label{imagebound}
 \dHaus(L_a,L_b)^2
 \le C\int_a^b\|H_t\|_{L^2(g_t)}\,\dd t
 \le C'\bigl(\sqrt{E(a)}-\sqrt{E(b)}\bigr).
\end{equation}
If $T=\infty$, the slices converge as currents and area measures
and in Hausdorff distance to an irreducible $I$-holomorphic curve
$Y$ of multiplicity one, with $\dHaus(L_t,Y)^4\le C E(t)$.
\end{lemma}
\begin{proof}
The evolution equations \cite[Lemma~2.1 and (2.5)--(2.6)]{TY} give
\[
 (\partial_t-\Delta_{L_t})\theta_t=0,\qquad
 F_t^*(\iota_{H_t}\omega)=-\dd\theta_t,\qquad
 -E'=\|\nabla\theta_t\|_2^2=\|H_t\|_2^2=:u^2 .
\]
Since $\int_M\sin\theta\,\dd\mu_{g_t}=\Imag Z(f)=0$, Proposition~\ref{iso} gives
$E\le\|\sin\theta\|_2^2\le C\|\nabla\sin\theta\|_2^2\le Cu^2$
using $1-\cos\theta\le\sin^2\theta$. This gives exponential decay
and $-(\sqrt E)'=u^2/(2\sqrt E)\ge u/(2\sqrt C)$ until $E=0$,
after which the flow is stationary. Integration gives the second bound in \eqref{imagebound}.

In a frame $e,Ie,Je,Ke$ one checks
$\eta\wedge\omega_I=-(\eta\circ K)\wedge\omega_J$ for every one-form $\eta$.
Thus Cartan's formula, $F_t^*\omega_J=0$ and integration by parts give
\begin{equation}\label{eq:transport}
 \partial_t\mu_t^I(\varphi)
 =\int_M\dd\theta_t\wedge F_t^*(\dd\varphi\circ K)
 =-\int_M\theta_t\,F_t^*\dd(\dd\varphi\circ K).
\end{equation}
For $d=\dHaus(L_a,L_b)>0$ choose $y$ on one image at distance $d$
from the other. Set $r=\min(d/2,r_0)\asymp d$, taking $r_0$ below the
injectivity radius. Choose a smooth cutoff $\varphi$ in $B_X(y,r)$
equal to $r$ on $B_X(y,r/2)$ with $|\dd\varphi|\le C$.
For $Q(t)=\mu_t^I(\varphi^2)$, \eqref{eq:transport} and Cauchy--Schwarz
give $|Q'|\le Cu\sqrt Q$. One endpoint value is zero and the other
is at least $cd^4$ by \eqref{eq:balls} and $\mu_t^I\ge\alpha\mu_{F_t}$.
Integrating from the zero endpoint to a maximizer gives
$cd^4\le\max Q\le C\sqrt{\max Q}\int_a^b u$, proving \eqref{imagebound}.

For $T=\infty$, \eqref{imagebound} gives a Hausdorff limit $Y$ with
$\dHaus(L_t,Y)^4\le CE(t)$. Since $E(t)\to0$, Section~\ref{sec:limits}
gives a positive holomorphic cycle $R$ of mass $A_0$ for every
subsequential current limit, with corresponding area limit $\|R\|$.
Its support is $Y$ by \eqref{eq:balls}. Each component has area in
$A_0\Z_{>0}$ by \eqref{eq:lattice} since $\Omega_I$ vanishes on it.
Thus $Y$ is irreducible and every limit equals $[Y]$.
\end{proof}

In Theorem~\ref{main:A}, any flow from $L_0\in\HH$ with $\cos\theta_0\ge\alpha>0$
that stays embedded for all time therefore converges to $D_{\HH}$
as currents, as area measures and in Hausdorff distance.
Indeed the maximum principle preserves the angle bound, and exactness of the
mean curvature form keeps the flow in $\HH$. Lemma~\ref{lem:nodalintersection}
then identifies $Y$.

\subsection{Identifying the limiting fiber}
For a closed Lagrangian immersion $F:M\to U$ in the fiber class $f$ put
$P=\pbase\circ F$. In an oriented orthonormal frame, holomorphicity of $\pbase$
and $\langle IX_1,X_2\rangle=\cos\theta$ give
\begin{equation}\label{eq:complexenergy}
 |\mathcal D P|=|\dd \pbase(X_2-IX_1)|,
 \qquad |X_2-IX_1|^2=2(1-\cos\theta).
\end{equation}
Under \eqref{almost}, Proposition~\ref{iso} thus gives
\begin{equation}\label{eq:oscillation}
 \sup_{x,y\in M}|P(x)-P(y)|\le C\Theta,\qquad
 \Theta=\|\theta\|_\infty .
\end{equation}

Along a flow in $U$ in normal parametrization,
$F_t^*\omega_K=-\sin\theta_t\,\dd\mu_{g_t}$ and
$F_t^*(\iota_{H_t}\omega)=-\dd\theta_t$ since $H_t=J\nabla\theta_t$.
Thus $\dd\Lambda=\omega+\ii\omega_K$ and Cartan's formula give
\begin{equation}\label{eq:flowprimitive}
 \dd(F_t^*\Lambda)=-\ii\sin\theta_t\,\dd\mu_{g_t},\qquad
 \partial_t(F_t^*\lambda)=\dd\bigl(\lambda(H_t)-\theta_t\bigr).
\end{equation}
In particular, the real periods are conserved.

\begin{theorem}[Conservation of the action and the limiting fiber]\label{immortal}
\pdfbookmark[3]{Theorem \thetheorem. The limiting fiber}{result.limit}%
Fix $\chi$ as in Section~\ref{sec:translate} and let $F_t:T^2\to X$ be the
flow from $M_{s,c}(\chi)$ on $[0,T)$. Given any neighborhood $U'\Subset U$
of $C_0$, the images stay in $U'$ and $F_t^*\lambda_c$ stays exact
for all sufficiently small $s>0$ and $|c|$. If $T=\infty$, the slices
converge to $C_{b^{-1}(c)}$ as integral currents, as area measures and
in Hausdorff distance. Convergence is smooth with multiplicity one on
compact subsets of the regular locus, and
\begin{equation}\label{eq:dynamicintro}
 \dHaus(L_t,C_{b^{-1}(c)})^4\le C E(0)e^{-\kappa t}
\end{equation}
with $C,\kappa>0$ independent of $s$ and $c$.
\end{theorem}
\begin{proof}
The flow remains Lagrangian \cite[\S4.2]{Smoczyk} and the grading lifts
along it. By \eqref{eq:initial} and the maximum principle,
$\cos\theta\ge1/2$ for small $s,|c|$. Lemma~\ref{lem:displacement} gives
$\dHaus(L_t,C_0)\le\dHaus(M_{s,c}(\chi),C_0)+CE(0)^{1/4}=o(1)$
uniformly in time and under the bounds of Section~\ref{sec:translate}.
Thus $L_t\subset U'$ and exactness persists by \eqref{eq:flowprimitive}
and $\dd\eta_*=0$.

For $T=\infty$, $\pbase$ is constant on the compact normalization of
the limit $Y$ in Lemma~\ref{lem:displacement}, so $Y=C_z$ by irreducibility
of the fibers. On translating any $t_i\to\infty$ to zero the area limit on $[-1,0]$
is static with multiplicity one. Appendix~\ref{app:regularity} gives smooth
single-sheeted convergence off the singular set. If $z\ne0$, pass
exactness to loops on $C_z$ using the resulting graphs. The periods
of $\eta_*$ are $(0,1)$ by transport, so \eqref{eq:actions} gives
$z\in\R$ and $b(z)=c$.

\par\Needspace{7\baselineskip}
If $z=0$, then $\|F_t^*\lambda\|_{L^\infty(g_t)}\to0$ by smooth
convergence off $p$, $\nu^*\lambda=0$ and $|\lambda|=O(\dist_X(\cdot,p))$
near $p$. For $c\ne0$, integrating this form with periods $(0,c)$
gives a surjection onto $\R/c\Z$ by winding number. The map's Lipschitz
constant tends to zero, contradicting the diameter bound in
Proposition~\ref{iso}. Thus $c=b(0)$ as well, and
\eqref{eq:dynamicintro} follows from Lemma~\ref{lem:displacement}.
\end{proof}

\section{Neck geometry and action matching}\label{sec:neck}

\begingroup
\linespread{1.13}\selectfont
\setlength{\parskip}{3pt plus 1pt minus 1pt}

To leading order, the neck size depends only on the conserved action
and the potential difference between the two points
$\{q_1,q_2\}=\nu^{-1}(p)$ on the sphere $\widetilde C_0$.
For the slices $F_i$ of Section~\ref{sec:inneraction}, let $c_i$ be the complementary action,
$\theta_i$ the Lagrangian angle and $\pi a_i$ the signed area of the projected waist.
Take $\delta_i\to0^+$ with $c_i/\delta_i\to\xi$ and
$\|\theta_i\|_\infty=O(\delta_i)$. Off $q_1,q_2$, write the exterior
displacement as $\delta_i\,\dd k_i$ with $k_i$ odd.
After extraction $k_i$ converges locally to $k$, which extends to the sphere.
With $b$ as in \eqref{eq:actions}, Proposition~\ref{prop:matching} gives
\[
 \frac{a_i}{b^{-1}(\delta_i)}
 =\frac{b(a_i)}{\delta_i}+o(1)
 \longrightarrow \xi+k(q_1)-k(q_2)\ge0 .
\]

Lee and Tsai~\cite[\S2.5]{LT24} use a potential for exact graphs over
a smooth minimal Lagrangian. Here the Lagrangian condition and reflection
symmetry give the \emph{exterior potential} $k_i$ away from the node.
Fix a small $d>0$. The paths in Figure~\ref{fig:paths} from $P=P_i$ at $u=d$
to its reflection have equal integrals by exactness (Theorem~\ref{immortal}).
With $z_i=\pbase\circ F_i$ and $\epsilon_i=c_i+\|\theta_i\|_\infty+|b(a_i)|$,
Sections~\ref{sec:inneraction}--\ref{sec:matching} give
\[
\begin{aligned}
 \int_{\gamma_{\mathrm{neck}}}F_i^*\lambda_{c_i}
 &=-\Real z_i(P)+b(a_i)+O(\epsilon_i d)+o_d(\epsilon_i),\\
 \int_{\gamma_{\mathrm{ext}}}F_i^*\lambda_{c_i}
 &=-\Real z_i(P)+c_i+2\delta_i k_i(P)+O_d(\epsilon_i^2).
\end{aligned}
\]
Cancelling $-\Real z_i(P)$ gives \eqref{match}. Since $\epsilon_i=O(\delta_i)$
by Lemma~\ref{lem:sliceaction}, we let $i\to\infty$ and then $d\downarrow0$
to obtain $(b(a_i)-c_i)/\delta_i\to 2k(q_1)=k(q_1)-k(q_2)$.
Equation~\eqref{eq:scale} converts action to waist area.
In Section~\ref{sec:heat}, heat flow on $\widetilde C_0$ explains how the same initial neck
can yield different lifetimes (Figure~\ref{fig:exterior}).

For the symmetric data of Section~\ref{sec:translate}, take $s_i\downarrow0$
and $0\le c_i=o(b(s_i))$. Let the $\sigma$-odd $\chi_i$ converge smoothly
to $\chi_\infty$ with supports in a common compact subset of
$U\setminus\{p\}$. Set
\begin{equation}\label{eq:nearby}
 L_i=M_{s_i,c_i}(\chi_i),\qquad
 h=h_*+\nu^*\chi_\infty.
\end{equation}

\begin{figure}[!htb]
\centering
\definecolor{pathink}{HTML}{192F44}
\definecolor{torusblue}{HTML}{0F5BA1}
\definecolor{torustint}{HTML}{EAF3FB}
\definecolor{waistred}{HTML}{BC4028}
\definecolor{modelgray}{HTML}{707B87}
\resizebox{\linewidth}{!}{%
\begin{tikzpicture}[
  line cap=round,line join=round, text=pathink,
  font=\fontsize{17}{18}\selectfont,
  wall/.style={draw=pathink,line width=1.03pt},
  contour/.style={draw=torusblue,line width=1.42pt},
  model/.style={draw=modelgray,line width=1.24pt,dash pattern=on 4.8pt off 3.4pt},
  route/.style={draw=pathink,line width=1.7pt},
  guide/.style={draw=pathink!80,line width=.78pt},
  marker/.style={fill=waistred,draw=white,line width=.72pt},
  arrow/.style={draw=pathink,line width=.94pt,-{Stealth[length=3.1mm,width=2.5mm]}},
  hd/.style={font=\fontsize{21}{23}\selectfont}]
\begin{scope}[xshift=-9.35cm]
% Exterior deformation of the smooth reference fiber.
\draw[contour] (-2.57,3.03)--(-1.68,3.03);
\node[hd,anchor=west,text=torusblue] at (-1.59,3.03) {$L_i$};
\draw[model] (.05,3.03)--(.94,3.03);
\node[hd,anchor=west,text=modelgray] at (1.01,3.03) {$C_{s_i}$};
% Draw both sides by reflection. The neck is common to the two profiles.
\def\neckedge{..controls (.92,-1.8) and (.69,-1.43)..(0,-1.43)}
\def\outer{(0,2.14)
 ..controls (1.40,2.14) and (2.12,1.63)..(2.82,1.15)
 ..controls (3.34,.794) and (3.77,.55)..(3.77,0)
 ..controls (3.77,-.88) and (2.19,-1.8)..(1.46,-1.8)\neckedge}
\def\inside{(1.924,-.07)..controls (1.537,.39) and (.962,.62)..(0,.62)}
\def\lip{(0,-1.01)..controls (.72,-1.01) and (1.8,-.47)..(2.12,.22)}
\foreach \side in {-1,1}{
 \begin{scope}[xscale=\side]
 \fill[torustint] \outer -- (0,-1.01)
   ..controls (.63,-1.01) and (1.43,-.61)..\inside --cycle;
 \draw[model] (0,1.78)..controls (1.94,1.78) and (3.36,1.1)..(3.36,0)
   ..controls (3.36,-1.11) and (2.15,-1.8)..(1.46,-1.8);
 \draw[contour] \outer;
 \draw[contour] \inside;
 \draw[contour] \lip;
 \draw[pathink!50,densely dashed,line width=.64pt] (1.08,-.75)..controls (.75,-.96) and (.75,-1.50)..(1.08,-1.73);
 \draw[pathink!55,line width=.64pt] (1.08,-.75)..controls (1.37333,-.96) and (1.37333,-1.49333)..(1.08,-1.73);
 \draw[route] (0,1.19)..controls (3.21,1.19) and (3.47,-.78)..(1.3,-1.23);
 \end{scope}}
\fill[pathink] (.18,1.19)--(-.12,1.31)--(-.07,1.19)--(-.12,1.07)--cycle;
\draw[route] (-1.3,-1.23)--(1.3,-1.23);
\fill[pathink,shift={(.70,-1.23)}] (.16,0)--(-.12,.115)--(-.07,0)--(-.12,-.115)--cycle;
\foreach \sgn in {-1,1}{\fill[pathink] (\sgn*1.3,-1.23) circle[radius=2.5pt];}
\node at (-3.23,2.07) {$\gamma_{\mathrm{ext}}$};
\draw[guide] (-3.02,1.83)--(-2.01,.83);
\node at (0,-.20) {$\gamma_{\mathrm{neck}}$};
\draw[guide] (-.27,-.52)--(-.60,-1.13);
\draw[waistred,line width=1.6pt,dash pattern=on 2.3pt off 3.8pt]
 (0,-1.01) arc[start angle=90,end angle=270,x radius=.13,y radius=.21];
\draw[waistred,line width=2pt] (0,-1.43)
 arc[start angle=-90,end angle=90,x radius=.13,y radius=.21];
\node[text=waistred] at (0,-1.96) {$\Gamma_i$};
\foreach \sgn in {-1,1}{
 \draw[guide] (\sgn*1.38,-1.34)--(\sgn*1.92,-1.88);}
\node[anchor=east] at (-1.85,-2.05) {$P_i$};
\node[anchor=west] at (1.85,-2.05) {$\iota_0P_i$};
\node at (0,-2.99) {$uv=s_i$ near the neck};
\end{scope}
% Nodal fiber and normalization.
\foreach \panel/\object in {0/{C_0},9.12/{\widetilde C_0}}{
\begin{scope}[xshift=\panel cm]
\node[hd] at (0,3.03) {$\object$};
\foreach \side in {-1,1}{
\begin{scope}[xscale=\side]
\def\outer{(0,1.78) .. controls (1.94,1.78) and (3.36,1.1)..(3.36,0)
  ..controls (3.36,-1.11) and (2.15,-1.8)..(1.46,-1.8)}
\def\inside{(1.924,-.07)..controls (1.537,.39) and (.962,.62)..(0,.62)}
\ifdim\panel pt=0pt
    \def\endx{0}
    \def\lip{..controls (.80,-1.8) and (.46,-1.58)..(0,-1.23)
      ..controls (.52,-.80) and (1.62,-.56)..(2.12,.22)}
\else
    \def\endx{.72}
    \def\lip{..controls (1,-1.8) and (.72,-1.54)..(.72,-1.23)
      ..controls (.72,-.84) and (1.78,-.54)..(2.12,.22)}
\fi
\fill[torustint] \outer \lip -- \inside --cycle;
\draw[wall] \outer \lip;
\draw[route] (1.3,-1.23)--(\endx,-1.23);
\draw[wall] \inside;
\draw[route] (0,1.19)..controls (3.21,1.19) and (3.47,-.78)..(1.3,-1.23);
\end{scope}}
\fill[pathink] (.18,1.19)--(-.12,1.31)--(-.07,1.19)--(-.12,1.07)--cycle;
\ifdim\panel pt=0pt
    \path[marker] (0,-1.23) circle[radius=3.6pt];
    \node[text=waistred] at (0,-1.88) {$p$};
    \node at (0,-2.99) {$uv=0$ near the node};
\else
    \node at (2.59,2.07) {$\gamma_{\mathrm{ext}}^{\,0}$};
    \draw[guide] (2.38,1.77)--(1.77,1.05);
    \foreach \pos/\idx in {-.72/1,.72/2}{
      \path[marker] (\pos,-1.23) circle[radius=3.6pt];
      \node[text=waistred] at (\pos,-2.08) {$q_{\idx}$};}
    \node at (0,-2.99) {$\nu(q_1)=\nu(q_2)=p$};
\fi
\end{scope}}
\draw[arrow] (-5.36,0)--(-3.66,0) node[midway,above=3pt] {$s_i\downarrow0$};
\draw[arrow] (5.46,0)--(3.66,0) node[midway,above=3pt] {$\nu$};
\end{tikzpicture}%
}
\caption{The initial torus $L_i$ (blue) and $C_{s_i}$ (dashed gray)
agree on the neck $uv=s_i$. The exterior deformation is exaggerated.
Both paths run from $P_i$ at $u=d$ to its reflection $\iota_0P_i$.
As $s_i\downarrow0$, the waist $\Gamma_i$ collapses to $p$.
Letting $i\to\infty$ at fixed cutoff radius $d$ and then $d\downarrow0$ gives
$\gamma_{\mathrm{ext}}^{\,0}$ from $q_1$ to $q_2$ on $\widetilde C_0$.}\label{fig:paths}
\end{figure}

\par\Needspace{6\baselineskip}
\subsection{Symmetry and the evolving waist}\label{sec:waistsym}

On $uv=s>0$ the reflection $\sigma(u,v)=(\bar v,\bar u)$ exchanges the ends
and fixes the waist $x=0$ in the coordinates
\[
 (u,v)=\sqrt{s}\,(e^{x+\ii y},e^{-x-\ii y}),
 \qquad \sigma(x,y)=(-x,y).
\]

\par\Needspace{10\baselineskip}
\begin{lemma}[Preservation of symmetry and the waist]\label{lem:waistsym}
Let $F_t:T^2\to X$ evolve by $\partial_tF_t=H_t$ from a symmetric torus
$M_{s,c}(\chi)$ of Section~\ref{sec:translate}. Set
$\iota_0=F_0^{-1}\circ\sigma\circ F_0$ and let $\Gamma\subset T^2$ be the
component of $\operatorname{Fix}(\iota_0)$ corresponding to the initial waist.
Throughout the smooth flow,
\[
 F_t\circ\iota_0=\sigma\circ F_t,
 \qquad \theta_t|_\Gamma=0.
\]
The curve $\Gamma$ remains geodesic in $(T^2,F_t^*g_X)$ even if $F_t$
ceases to be embedded. For sufficiently small $s>0$ and $|c|$,
$F_t(\Gamma)$ stays in the coordinate bidisk of \eqref{eq:realchart},
where it satisfies $v=\bar u$ and $\pbase=|u|^2\ge0$.
\end{lemma}
\begin{proof}
Since $\sigma$ is an isometry, $F_t\circ\iota_0$ and $\sigma\circ F_t$
solve the same flow with the same initial data. Uniqueness
\cite[Propositions~3.1--3.3]{Smoczyk} gives the symmetry.
Thus $\iota_0$ remains an orientation-reversing isometry of $F_t^*g_X$,
so its fixed curve $\Gamma$ is geodesic and
$F_t(\Gamma)\subset\operatorname{Fix}(\sigma)$.

Since $\sigma^*\Omega=-\overline{\Omega}$ and $\iota_0$ reverses
orientation, the small initial Lagrangian angle is odd under $\iota_0$.
The heat equation preserves this oddness, so $\theta_t$ vanishes on $\Gamma$.

Fix a small bidisk of radius $d$ in \eqref{eq:realchart}. For small $s>0$
and $|c|$, Theorem~\ref{immortal} with $U'\subset\{|\pbase|<d^2\}$ gives
$|\pbase|<d^2$ throughout the flow, uniformly in \eqref{eq:nearby} by
the bounds in Section~\ref{sec:translate}. On the fixed locus in this
bidisk, $v=\bar u$ and $\pbase=|u|^2$. Thus the waist cannot reach the
boundary, where $|u|=|v|=d$ would give equality.
\end{proof}

For \eqref{eq:nearby} write $L_i(t)=F_{i,t}(T^2)$ for the image of the
evolving immersion $F_{i,t}$, $0\le t<T(L_i)$. Set
$z_i=\pbase\circ F_{i,t}$, $\Theta_i(t)=\|\theta_i(t)\|_\infty$
and $\mathcal K_i(t)=\|\sff_{L_i(t)}\|_\infty$.

We use the signed area of the projected waist to track the neck size
(see~\eqref{eq:product}).

\begin{definition}[Waist parameter]\label{def:waist}
Orient $\Gamma_i$ by increasing $\arg u$ at $t=0$.
Define the \emph{waist parameter} by
\begin{equation}\label{gauge}
 a_i(t):=-\frac1{2\pi}\Imag\int_{\Gamma_i}F_{i,t}^*\Lambda.
\end{equation}
\end{definition}

On $\Gamma_i$ write $u\circ F_{i,t}=x_1+\ii x_2$.
For small $s_i$ and $|c_i|$, Lemma~\ref{lem:waistsym} gives $v=\bar u$, so
\[
 \left.F_{i,t}^*\Lambda\right|_{\Gamma_i}
 =\tfrac12(u\,\dd\bar u-\bar u\,\dd u)
 =-\ii(x_1\,\dd x_2-x_2\,\dd x_1).
\]
Thus $\int_{\Gamma_i}F_{i,t}^*\Lambda=-2\pi\ii a_i(t)$ and
\[
 \pi a_i(t)=\frac12\int_{\Gamma_i}(x_1\,\dd x_2-x_2\,\dd x_1)
\]
is the signed area counted with winding number. Initially the projection
traces $|u|=\sqrt{s_i}$ once counterclockwise, so $a_i(0)=s_i$.
More generally, \eqref{eq:flowprimitive} preserves the zero real period
in $U$ (cf.~\cite[\S6, before Proposition~6.1]{NevesZero}).

We call $B_i(t):=b(a_i(t))$ the \emph{waist action}. For $a_i(t)>0$
it is the action of the model fiber with the same projected waist area.
Section~\ref{sec:inneraction} justifies its use for either sign.

\subsection{Exterior convergence}\label{sec:exteriorflow}
We prove smooth convergence to $C_0$ off $p$ uniformly over all smooth
times. This gives the exterior graphs for Section~\ref{sec:matching}.
A local heat estimate then controls the angle near $p$ from its exterior
values. To apply local regularity near time zero, extend the flow by
\[
 F_{i,t}=\exp_{F_{i,0}}(tH_{i,0})\qquad(-1\le t\le0).
\]
The velocities agree at zero. By Section~\ref{sec:translate}, $H_{i,0}$
vanishes near $p$ and is $O(b(s_i))$ smoothly on the compact exterior.

We use two consequences of Gaussian monotonicity proved in
Appendix~\ref{app:regularity}. The area in every ball of radius $r$
is at most $Cr^2$ for $t\ge-1/2$. After translating a smooth time
$t_i\ge0$ to zero and dilating parabolically by any factor at least
one, suppose the area measures converge on each slice of a fixed
backward interval to a static limit. Then convergence near each smooth
multiplicity-one point is embedded and spatially smooth up to time zero.

\par\Needspace{7\baselineskip}
\begin{lemma}[Uniform exterior convergence]\label{lem:exteriorsmooth}
For the family \eqref{eq:nearby}, uniformly for $0\le t<T(L_i)$, $L_i(t)\to C_0$
in Hausdorff distance, as area measures and smoothly with multiplicity one
on compact sets off $p$.
\end{lemma}
\begin{proof}
For arbitrary $0\le t_i<T(L_i)$, \eqref{imagebound} gives
$L_i(t_i)\to C_0$ in Hausdorff distance. Since $E_i(t_i)\le E_i(0)\to0$,
the calibration argument in Section~\ref{sec:limits} gives a positive
holomorphic cycle of mass $A_0$ supported on $C_0$ for every current limit.
As $C_0$ is irreducible of area $A_0$, this cycle is $[C_0]$ and
the area measures converge to $\|[C_0]\|$. The $C^1$-small exterior
deformation preserves both convergences for $-1\le t<0$.
Local regularity on backward intervals ending at $t_i$ now applies off $p$.
\end{proof}

We apply the next estimate to the angle here and in Proposition~\ref{exterior}.

\par\Needspace{9\baselineskip}
\begin{lemma}[Control from the exterior]\label{lem:exteriorcontrol}
Let $v$ solve the heat equation along the flow with $|v|\le A$ on
$[t-\eta,t]$, where $0<\eta\le t$. For sufficiently small $d>0$, set
\[
 r(x,s)=\dist_X(F_s(x),p),\qquad
 M=\sup_{\substack{t-\eta\le s\le t\\r(x,s)\ge d}}|v(x,s)|.
\]
Then
\begin{equation}\label{eq:localangle}
 \|v(t)\|_\infty\le M+Ad^2/\eta .
\end{equation}
\end{lemma}
\begin{proof}
Since $\nabla_X^2\dist_X(\cdot,p)^2=2g_p$ at $p$, on $\{r<d\}$ we have
\[
 (\partial_s-\Delta_{L_s})r^2
 =-\operatorname{tr}_{TL_s}\nabla_X^2\dist_X(\cdot,p)^2\le-3 .
\]
Thus $w=M+(A/\eta)(d^2-r^2+t-s)$ satisfies
\[
 (\partial_s-\Delta_{L_s})w
 =\frac A\eta\bigl(-(\partial_s-\Delta_{L_s})r^2-1\bigr)
 \ge\frac{2A}{\eta}.
\]
Since $w\ge\pm v$ at $s=t-\eta$ and on $r=d$, the maximum principle
gives $|v(\cdot,t)|\le w(\cdot,t)$ inside the ball, proving \eqref{eq:localangle}.
\end{proof}

For the collapse rates in Corollary~\ref{cor:rates} we also consider a
single immortal flow with $c=0$ and fixed small $s$. By
Theorem~\ref{immortal} it converges smoothly to $C_0$ off $p$. Apply
Lemma~\ref{lem:exteriorcontrol} with $v=\theta$, $\eta=1$ and $A=\Theta(0)$.
Letting $t\to\infty$ and then $d\downarrow0$ gives $\Theta(t)\to0$.

\subsection{Estimating the neck action}\label{sec:inneraction}
Take $F_i=F_{i,t_i}$ at arbitrary smooth times in \eqref{eq:nearby},
or $F_i=F_{t_i}$ as $t_i\to\infty$ on the fixed immortal flow with $c_i=0$.
We suppress the time argument in $a_i,B_i,\Theta_i,z_i$ and denote
the induced area form by $\dd\mu_i$. In both cases
$\Theta_i+\|z_i\|_\infty\to0$ by Section~\ref{sec:exteriorflow} and,
for \eqref{eq:nearby}, the maximum principle and \eqref{eq:initial}.
Orient both paths in Figure~\ref{fig:paths} from the $q_1$-end to the $q_2$-end.

For the neck integral of $F_i^*\lambda_{c_i}$ we estimate $uv-a_i$ pointwise.
Compare the use of $|zw|$ as a weighted distance to $\{zw=0\}$ in
\cite[proof of Lemma~3.5]{LSS}.

Take a small bidisk $\{|u|,|v|\le d\}$ in \eqref{eq:realchart} where
$\eta_*=0$ and $\Lambda=\tfrac12(u\,\dd v-v\,\dd u)$.
In particular, $\lambda_{c_i}=\lambda$ throughout the neck.
For fixed small $d$ the preimage is eventually an annulus containing
$\Gamma_i$, oriented compatibly with the cut $|u|=d$ of degree one in $u/d$.
Indeed, in \eqref{eq:nearby} both cuts stay transverse and avoid the
corners throughout the flow by Lemma~\ref{lem:exteriorsmooth}, so isotopy
preserves the initial configuration. For a fixed flow first keep one such
$d_0$ by taking the initial $s$ sufficiently small. At late times smaller
fixed cuts remove two collars by smooth convergence off $p$, and
$z_i=|u|^2\to0$ on $\Gamma_i$.

Write $\rho=\max(|u|,|v|)$ and $Q_r=\{\rho\le r\}$. Suppose the $u$-cut
$\gamma_r$ of $Q_r$ is a graph bounding a subannulus $A_r$ with $\Gamma_i$
in $F_i^{-1}(Q_r)$. Orient $\gamma_r$ by increasing $\arg u$, so
$\partial A_r=\gamma_r-\Gamma_i$. On $\gamma_r$, $u=re^{\ii y}$ gives
$\Lambda=\tfrac12\dd z-\ii z\,\dd y$. Using the waist integral
after Definition~\ref{def:waist}, Stokes' theorem, \eqref{eq:flowprimitive}
and the area bound of Section~\ref{sec:exteriorflow}, we obtain
\begin{equation}\label{eq:meanproduct}
 \begin{aligned}
 \left|\frac1{2\pi}\int_0^{2\pi}z_i(re^{\ii y})\,\dd y-a_i\right|
 &=\frac1{2\pi}\left|\int_{A_r}\dd(F_i^*\Lambda)\right|\\
 &=\frac1{2\pi}\left|\int_{A_r}\sin\theta_i\,\dd\mu_i\right|
 \le\frac{\Theta_i}{2\pi}\operatorname{Area}(A_r)
 \le C\Theta_i r^2 .
 \end{aligned}
\end{equation}

For one fixed small $r$ this holds throughout the flows in \eqref{eq:nearby}
for large $i$, and at late times on the fixed flow. Thus $a_i\to0$.
Comparing with the average by \eqref{eq:oscillation} gives the following
bound, where we also introduce the error scale $\epsilon_i$.
\begin{equation}\label{eq:slicescale}
 \|z_i-a_i\|_\infty\le C\Theta_i,\qquad
 \epsilon_i:=c_i+\Theta_i+|B_i|\longrightarrow0 .
\end{equation}
If $\epsilon_i=0$, then $z_i=a_i=0$ everywhere, collapsing the
immersed waist to a point. Hence $\epsilon_i>0$, and \eqref{eq:log}
gives $|a_i|=o(\epsilon_i)$ and $\|z_i\|_\infty=O(\epsilon_i)$.

Integrating the error in \eqref{eq:slicescale} against $\dd r/r$ in
Lemma~\ref{lem:radial} would cost a logarithmic factor. To avoid this
loss we first rescale on outer annuli to prove \eqref{eq:product}.

\begin{lemma}[Dilation at the node]\label{lem:dilate}
Let $\ell_i\to0^+$ and $A_i\to A$. For fixed small $d_0>0$, assume
\begin{equation}\label{eq:pin}
 |uv-A_i\ell_i^2|=o(\ell_i^2+\ell_i\rho)
 \qquad\text{uniformly on }Q_{d_0}.
\end{equation}
Then $F_i/\ell_i$ converges in area on compact sets to $\{uv=A\}$
in $g_p$, smoothly and with multiplicity one off the crossing if $A=0$,
and everywhere if $A\ne0$.
\end{lemma}
\begin{proof}
In $(U,V)=(u,v)/\ell_i$, quadratic area growth and absence of boundary
on fixed compact sets give subsequential current and area limits $T,\mu$.
Testing with the rescaled K\"ahler form times a cutoff gives
$T(\varphi\omega_{I,p})=\mu(\varphi)$ since $\Theta_i\to0$, hence
$\|T\|=\mu$ by comass one and lower semicontinuity.
By \eqref{eq:pin} and constancy \cite{Fed}, $T$ consists of the components
of $UV=A$ with constant multiplicities. The crossing carries no atom
by quadratic area growth.

On $0<r\le|U|\le R$, \eqref{eq:pin} gives
$(r-o(1))|V|\le |A_i|+o(1)$, so $|V|$ is uniformly bounded.
Projection onto $U$ has degree one there. The $u$-cut of $Q_{d_0}$
winds once, and on the $v$-cut division by $|V|=d_0/\ell_i$ gives
$|U|\le |A_i|\ell_i/d_0+o(1)=o(1)$.
Testing with pullbacks of two-forms supported in the annulus, cut off
at large fixed $|V|$, preserves the degree in the limit. Reflection
reverses the orientations of the source and the complex coordinate plane, giving degree one also for $V$.
This fixes all multiplicities, and \eqref{eq:balls} excludes accumulation off the support.

To see that the area limit is static on fixed backward intervals, set
$t=t_i+\ell_i^2\tau$ and $\varphi_i=\varphi((u,v)/\ell_i)$ for
$\varphi\in C_c^\infty(\C^2)$. For $t\ge0$, suppressing the flow index,
\eqref{eq:transport} gives
\[
 \left|\frac{\dd}{\dd\tau}\bigl(\ell_i^{-2}\mu_t^I(\varphi_i)\bigr)\right|
 \le C_\varphi\Theta(t)\ell_i^{-2}\mu_{F_t}(\operatorname{supp}\varphi_i)
 \le C_\varphi\Theta(t)=o(1).
\]
Here the time and area factors cancel, and Section~\ref{sec:exteriorflow}
gives the area bound and uniform smallness of the angle. Thus the
calibrated and area limits agree. For $t<0$ the extension is stationary
near $p$. The rescaled embeddings $\Phi$ of Appendix~\ref{app:regularity}
converge smoothly to $\dd\Phi_p$, so local regularity gives the assertion.
\end{proof}

\par\Needspace{8\baselineskip}
\begin{lemma}[Control of the product]\label{lem:product}
For some fixed $d_0>0$ and $C$ independent of $i$ we have
\begin{equation}\label{eq:product}
 |uv-a_i|\le C\epsilon_i(\rho+\epsilon_i^{1/6})\quad\text{in }Q_{d_0}.
\end{equation}
\end{lemma}
\begin{proof}
Suppress $i$ and set $r_*=\epsilon^{1/3}$. Fix $d_1>0$ small.
Over $r_*\le |u|\le d_1$ in the chart we have a single graph with bounded
slope. Indeed, at any scale $\ell\ge r_*$ tending to zero,
$|uv|/\ell^2\le C\epsilon^{1/3}$, so Lemma~\ref{lem:dilate} applies
with $A=0$. All points with $|u|=\ell$ have $|v|/\ell=o(1)$,
so smooth multiplicity-one convergence near $|U|=1$, $V=0$ gives the graph.
Scales bounded away from zero are covered by exterior convergence.
The reflected graph gives the other end. Shrinking $Q_{d_1}$ to
$Q_r$ for $r_*\le r\le d_1$ removes two collars and retains the waist
since $\rho^2=z\le C\epsilon$ there. Thus \eqref{eq:meanproduct}
holds throughout this range.

Write $u=x+\ii y$. On the first graph the slope bound gives
$\dd\mu\le C\,\dd x\,\dd y$ as measures.
By \eqref{chart} and \eqref{eq:flowprimitive},
\[
 -2\ii\,\partial_{\bar u}v\,\dd x\wedge\dd y
 =\dd u\wedge\dd v=-\ii\sin\theta\,\dd\mu .
\]
Hence $w=z-a$ satisfies $|\partial_{\bar u}w|=|u\,\partial_{\bar u}v|
\le C\Theta|u|$, while \eqref{eq:slicescale} gives $\|w\|_\infty\le C\Theta$.

For $2r_*\le r=|u|\le d_1/2$ apply Cauchy--Green on $r_*<|\eta|<d_1$
with kernel $(\eta-u)^{-1}-\eta^{-1}=u/[\eta(\eta-u)]$, since $1/\eta$
is holomorphic there.
The outer circle contributes $O(\Theta r)$ and the area term is bounded by
$C\Theta r\int_{|\eta|<d_1}|\eta-u|^{-1}\,\dd A(\eta)\le C\Theta r$.
On the clockwise inner circle $-1/\eta$ gives the mean of $w$,
$O(\Theta r_*^2)$ by \eqref{eq:meanproduct}, and $(\eta-u)^{-1}$
contributes $O(\Theta r_*/r)$. Hence $|w|\le C\Theta(r+r_*/r)\le C\Theta r$
for $r\ge\sqrt{r_*}=\epsilon^{1/6}$.

On $V=F^{-1}(Q_{\sqrt{r_*}})$ we have $|V|\le Cr_*<A_0/2$ for large $i$
and $|\mathcal D w|\le C\Theta\sqrt{r_*}$ by \eqref{eq:complexenergy}.
By reflection $|w|\le C\Theta\sqrt{r_*}$ on both cuts, so
Proposition~\ref{iso} yields $\sup_V|w|\le C\Theta(\sqrt{r_*}+r_*)$.
Since $\Theta\le\epsilon$, this proves \eqref{eq:product} with $d_0=d_1/2$.
\end{proof}

\par\Needspace{8\baselineskip}
With \eqref{eq:product} we can now apply Lemma~\ref{lem:dilate} down to the action scale.
\begin{corollary}[Rescaling at the action scale]\label{cor:actionscale}
If $\ell_i\to0^+$ and $\epsilon_i=O(b(\ell_i^2))$, then
$A_i=a_i/\ell_i^2$ is bounded. Along any subsequence with $A_i\to A$,
the rescaled immersions $\ell_i^{-1}F_i$ converge in area on compact sets to $\{UV=A\}$,
where $(U,V)=(u,v)/\ell_i$. Convergence is smooth with multiplicity one
on the regular locus.
\end{corollary}
\begin{proof}
Since $|b(a_i)|\le\epsilon_i$, \eqref{eq:scale} bounds $A_i$.
By \eqref{eq:product},
\[
 \frac{|uv-A_i\ell_i^2|}{\ell_i^2+\ell_i\rho}
 \le C\left(\frac{\epsilon_i}{\ell_i}
             +\frac{\epsilon_i^{7/6}}{\ell_i^2}\right)=o(1),
\]
where the last step follows from \eqref{eq:log}. Thus \eqref{eq:pin}
holds and Lemma~\ref{lem:dilate} applies.
\end{proof}

For the logarithmic term in \eqref{eq:log}, see \cite[Remark~3.2]{Vu}
on focus--focus actions. For the analogous growth of the primitive on a
two-dimensional Lawlor neck, see \cite[p.~76, (15)]{Butscher}.

\begin{lemma}[Action through the neck]\label{lem:radial}
Let $P$ be the point on the $u$-end with $u=d$ for fixed $0<d<d_0$.
The integral $\mathcal I_i$ of $F_i^*\lambda_{c_i}$ from $P$ to
$\iota_0 P$ through the neck satisfies
\begin{equation}\label{eq:radial}
 \mathcal I_i+\Real z_i(P)=B_i+O(\epsilon_i d)+o_d(\epsilon_i).
\end{equation}
\end{lemma}
\begin{proof}
Suppress $i$. Put $s_*=b^{-1}(\epsilon)$ and $R=3\sqrt{s_*}$.
By \eqref{eq:log}--\eqref{eq:scale}, $R^2=o(\epsilon)$ and
$a/s_*=B/\epsilon+o(1)$ with $|B|\le\epsilon$. For $\ell\ge R$
tending to zero, $\epsilon\le b(\ell^2)$, so Corollary~\ref{cor:actionscale}
applies along any subsequence with $a/\ell^2\to A$. Since $|A|\le1/9$,
the model meets each face of $Q_1$ transversely in a single graph and
misses the corners. By exterior convergence at fixed scales this holds
for all cuts from $d$ down to $R$ for large $i$. They sweep out two
collars, leaving $F^{-1}(Q_R)$ connected.

Join the two reflected endpoints at radius $R$ by a path of length
$O(R)$ in $F^{-1}(Q_{2R})$. Indeed, for small fixed $\beta>0$ take a
maximal intrinsically $\beta R$-separated set in $F^{-1}(Q_R)$.
The disjoint balls of radius $\beta R/2$ have area at least
$c_\beta R^2$ by \eqref{eq:balls} and lie over
$Q_{2R}$, so their number is bounded. The balls of twice the radius
cover the connected set and give a chain inside $F^{-1}(Q_{2R})$.
The integral on this path is $O(R^2)$ since $|\lambda|\le CR$ there.

On the radial arc $u=r$ we have $\lambda=\tfrac12\dd\Real z-
\Real z\,\dd r/r$. The reversed reflected arc contributes equally since $\sigma^*\lambda=-\lambda$ here.
Thus by \eqref{eq:product},
\[
 \mathcal I+\Real z(P)=2\int_R^d\Real z(r)\frac{\dd r}r+O(R^2)
 =2a\log(d/R)+O(R^2+\epsilon d+\epsilon^{7/6}|\log\epsilon|).
\]
Since $R=3\sqrt{s_*}$ and $b(s_*)=\epsilon$, \eqref{eq:log} gives
\[
 \begin{aligned}
 2a\log(d/R)
 &=a\log(1/s_*)+O_d(|a|)\\
 &=\frac{a}{s_*}\epsilon+O_d(|a|)=B+o_d(\epsilon),
 \end{aligned}
\]
using $a/s_*=B/\epsilon+o(1)$ and $|a|=o(\epsilon)$.
\end{proof}

\subsection{Matching the neck and exterior actions}\label{sec:matching}
On a Lawlor neck of dimension $m\ge3$, the difference of the limiting values
of a Liouville primitive \cite[Definition~2.10]{IJO} enters the matching
conditions in \cite[(2.21) and (4.12)]{STW}. For the double-point action
under zero-area surgery, see \cite[proof of Lemma~8.1]{DR}.

The punctured normalization $\widetilde C_0^*=\widetilde C_0\setminus\{q_1,q_2\}$
is a cylinder. We use the fibration coordinate $z=\pbase$ to describe
the exterior by a single potential on each fixed compact subcylinder.

Flow from the real section $\Sigma_0$ of Lemma~\ref{lem:periods} for complex
time $\zeta$ along $V$ defined by $\iota_V\Omega_I=\dd z$. It is complete
on the compact fibers and equals $u\partial_u-v\partial_v$ near $p$.
It lifts to the normalization with simple zeros at $q_1,q_2$, hence
equals $W\partial_W$ by linearization at $q_1$ in the coordinate $W$
taking $q_1,q_2$ and the section point to $0,\infty,1$. Thus $W=e^\zeta$.
Time $2\pi\ii$ acts trivially near the node by \eqref{chart}, hence
on each nearby irreducible fiber by holomorphicity. For fixed $M$ and
small $|z|$ this gives coordinates on $|\Real\zeta|\le M$ modulo $2\pi\ii$ with
\[
 \Omega_I=\dd\zeta\wedge\dd z,\qquad
 \sigma(\zeta,z)=(-\bar\zeta,\bar z).
\]
The identities follow from contraction with $V$, $\sigma^*\Omega_I=-\overline{\Omega_I}$
and the real section. Injectivity persists from $z=0$ by compactness
and the inverse function theorem.

By Lemma~\ref{lem:exteriorsmooth} and the fixed-flow convergence in
Section~\ref{sec:exteriorflow}, the exterior is eventually a graph
$G_{i,t}(\zeta)=(\zeta,z_i(\zeta,t))$ on each such cylinder.
The Lagrangian condition gives
$\dd\Real(z_i\,\dd\zeta)=-G_{i,t}^*\omega=0$.
On the central circle $\Real\zeta=0$, reflection makes $z_i$ real,
so this form restricts to zero there. Since the circle generates the
first homology of the cylinder, the form is exact.

\par\Needspace{6\baselineskip}
\begin{definition}[Exterior potential]\label{def:exteriorpotential}
Fix a scale $\delta_i>0$ independent of time. On each fixed cylinder
$|\Real\zeta|\le M$ where the graph is defined, the \emph{exterior potential}
$k_i$ is the unique function satisfying
\begin{equation}\label{eq:potential}
 \delta_i\,\dd k_i=\Real(z_i\,\dd\zeta),\qquad k_i|_{\Real\zeta=0}=0 .
\end{equation}
\end{definition}

Uniqueness makes $k_i$ odd under reflection and compatible on nested
cylinders. We write $k_i(P)$ for its value at the projection of $P$
to the cylinder.

\par\Needspace{7\baselineskip}
\begin{lemma}[Matching at a fixed cut]\label{lem:fixedcut}
For fixed small $d>0$, let $P=P_i$ be the point at $u=d$ in
Lemma~\ref{lem:radial}. Then
\begin{equation}\label{match}
 B_i=c_i+2\delta_i k_i(P)+O(\epsilon_i d)+o_d(\epsilon_i),
\end{equation}
where the constant in $O(\epsilon_i d)$ is independent of $d$.
\end{lemma}
\begin{proof}
Choose the cylinder large enough to contain the projection of the exterior
path in Figure~\ref{fig:paths}. On the product neighborhood,
$\lambda_c+\Real(z\,\dd\zeta)$ is closed and restricts to $-c\,\dd h_*$
at $z=0$. It therefore has a primitive $\mathcal P_c$ equal to $-ch_*$ there.
Pulling back by $G_i=G_{i,t_i}$ and using \eqref{eq:potential} gives
\[
 G_i^*\lambda_{c_i}=\dd(\mathcal P_{c_i}\circ G_i-\delta_i k_i).
\]

At fixed $u$ near $P$ we have $\lambda_c=\tfrac12\dd\Real z$,
and at fixed $v$ near $Q=\iota_0P$ the sign reverses.
Since $z\,\dd\zeta$ vanishes at $z=0$ and $h_*$ equals
$\tfrac12$ and $-\tfrac12$ on the respective ends, Taylor expansion gives
\[
 \begin{aligned}
 \mathcal P_{c_i}(P)&=-c_i/2+\tfrac12\Real z_i(P)+O_d(\epsilon_i^2),\\
 \mathcal P_{c_i}(Q)&=\phantom{-}c_i/2-\tfrac12\Real z_i(P)+O_d(\epsilon_i^2).
 \end{aligned}
\]
Here we evaluate $\mathcal P_{c_i}$ at the image points and use
$z_i(Q)=\overline{z_i(P)}$. Exactness on the torus and oddness of $k_i$ give
\[
 \begin{aligned}
 \mathcal I_i
 &=\int_{\gamma_{\mathrm{ext}}}F_i^*\lambda_{c_i}
   =[\mathcal P_{c_i}-\delta_i k_i]_P^Q\\
 &=\mathcal P_{c_i}(Q)-\mathcal P_{c_i}(P)+2\delta_i k_i(P)\\
 &=c_i+2\delta_i k_i(P)-\Real z_i(P)+O_d(\epsilon_i^2).
 \end{aligned}
\]
Comparing with \eqref{eq:radial} cancels $-\Real z_i(P)$ and proves
\eqref{match}.
\end{proof}

We now derive the identities used for compactness below and for the heat
equation in Section~\ref{sec:exteriorheat}. In graph coordinates write
$\dd\mu_i=J_i\,\dd\mu_{\widetilde C_0}$ and use $*,\Delta$ on $\widetilde C_0$.
Then
\begin{equation}\label{ident}
 \Delta k_i=J_i\frac{\sin\theta_i}{\delta_i},\qquad
 \partial_t k_i=\frac{\theta_i}{\delta_i}.
\end{equation}
Indeed, $z_i\,\dd\zeta=\delta_i(\dd k_i+\ii *\dd k_i)$ by
\eqref{eq:potential}. Taking the exterior derivative gives
\[
 \begin{aligned}
 \delta_i(\Delta k_i)\,\dd\mu_{\widetilde C_0}
 &=\delta_i\,\dd(*\dd k_i)=\Imag\dd(z_i\,\dd\zeta)\\
 &=-G_{i,t}^*\omega_K=\sin\theta_i\,\dd\mu_i .
 \end{aligned}
\]
At fixed $\zeta$ the graph velocity differs from $H_i$ by a tangent
vector, which pairs trivially with the tangent space under $\omega$. Thus
\[
 \delta_i\,\dd(\partial_t k_i)
 =\Real(\partial_t z_i\,\dd\zeta)
 =-G_{i,t}^*(\iota_{H_i}\omega)=\dd\theta_i .
\]
The central circle $\Real\zeta=0$ lies in the exterior fixed locus, away from the waist.
There $\partial_t k_i=0$ by \eqref{eq:potential} and $\theta_i=0$ by
oddness as in Lemma~\ref{lem:waistsym}. This fixes the time-dependent
constant (cf.~\cite[(2.8)]{LT24}).

\par\Needspace{10\baselineskip}
\begin{lemma}[Control of the neck and compactness of the exterior potential]\label{lem:sliceaction}
For the slices of Section~\ref{sec:inneraction},
$\|z_i\|_\infty+|B_i|=O(c_i+\Theta_i)$.
Suppose $c_i+\Theta_i=O(\delta_i)$ with $\delta_i\to0^+$.
After extraction $k_i\to k$ in $C^1_{\rm loc}(\widetilde C_0^*)$,
where $k$ extends to an odd Lipschitz function with
$\|k\|_{C^{0,1}(\widetilde C_0)}\le C\limsup_i(c_i+\Theta_i)/\delta_i$.
\end{lemma}
\begin{proof}
On each fixed subcylinder \eqref{eq:potential} gives
$\delta_i\|k_i\|_{C^1}\le C_M\|z_i\|_\infty$ by integration from the
central circle. Lemma~\ref{lem:fixedcut} and \eqref{eq:slicescale} give
\[
 \begin{aligned}
 |B_i|&\le c_i+C_d\|z_i\|_\infty+Cd\epsilon_i+o_d(\epsilon_i)\\
 &\le c_i+C_d(\Theta_i+|a_i|)+Cd\epsilon_i+o_d(\epsilon_i)\\
 &\le c_i+C_d\Theta_i+Cd\epsilon_i+o_d(\epsilon_i),
 \end{aligned}
\]
since $|a_i|=o(\epsilon_i)$. Fix $d$ with $Cd<1/2$. Adding $c_i+\Theta_i$
and absorbing for large $i$ gives $\epsilon_i=O(c_i+\Theta_i)$.

For $R=\limsup_i(c_i+\Theta_i)/\delta_i$ we now have
$\limsup_i\epsilon_i/\delta_i\le CR$ and $a_i=o(\delta_i)$.
The local bounds and \eqref{ident} give interior $W^{2,4}$ bounds,
hence subsequential $C^1_{\rm loc}$ convergence to an odd $k$.
Near $q_1$, at each fixed $(u,0)$ with $u\ne0$, \eqref{eq:product}
on the converging graphs gives $\limsup_i|z_i|/\delta_i\le CR|u|$.
Thus $|\dd k|\le CR$ by \eqref{eq:potential} since $\dd\zeta=\dd u/u$
there. Reflection and the compact cylinder bound cover the rest,
giving the Lipschitz extension and norm bound as $k$ vanishes on the central circle.
\end{proof}

\par\Needspace{8\baselineskip}
\begin{proposition}[Matching the two actions]\label{prop:matching}
Under the hypotheses of Lemma~\ref{lem:sliceaction}, let
$c_i/\delta_i\to\xi$ and $k_i\to k$ in $C^1_{\rm loc}(\widetilde C_0^*)$.
Then, uniformly on $\Gamma_i$,
\begin{equation}\label{eq:conformalscale}
 \frac{B_i}{\delta_i},\qquad \frac{a_i}{b^{-1}(\delta_i)},\qquad
 \frac{z_i}{b^{-1}(\delta_i)}\longrightarrow \xi+k(q_1)-k(q_2)\ge0 .
\end{equation}
\end{proposition}
\begin{proof}
At the fixed cut $u=d$, local convergence and the gradient bound
give $k_i(P)=k(q_1)+O(d)+o_d(1)$. By Lemmas~\ref{lem:fixedcut}
and~\ref{lem:sliceaction},
\[
 B_i/\delta_i=\xi+2k(q_1)+O(d)+o_d(1).
\]
Let $d\downarrow0$ and use $k(q_2)=-k(q_1)$ and \eqref{eq:scale}.
On $\Gamma_i$ we have $\rho^2=z_i\ge0$. By \eqref{eq:product}
and Lemma~\ref{lem:sliceaction},
\[
 \begin{aligned}
 \sup_{\Gamma_i}|z_i-a_i|
 &\le C\epsilon_i\bigl(\|z_i\|_\infty^{1/2}+\epsilon_i^{1/6}\bigr)\\
 &=O(\delta_i^{7/6})=o(b^{-1}(\delta_i)),
 \end{aligned}
\]
where the last step uses \eqref{eq:log}. This gives the uniform limit
on the waist and its nonnegativity.
\end{proof}

\par\endgroup

\section{Heat evolution and lifetime bounds}\label{sec:heat}

\begingroup
\linespread{1.17}\selectfont
\setlength{\parskip}{3pt plus 1pt minus 1pt}

At a smooth special Lagrangian the angle linearizes to the Laplacian
on potentials (see Lee and Tsai~\cite[Proposition~4.1]{LT24}).
Here the limiting exterior potential solves the heat equation on the
whole normalization $\widetilde C_0$, including $q_1,q_2$.
For $k\in C^0(\widetilde C_0)$ and $\Delta=\operatorname{div}\nabla$, set
\begin{equation}\label{eq:heatjump}
 j_k(t):=(e^{t\Delta}k)(q_1)-(e^{t\Delta}k)(q_2).
\end{equation}
Since $\iota$ is an isometry, odd data remain odd and have zero mean.
Thus for odd $k$, $j_k(t)=2(e^{t\Delta}k)(q_1)\to0$. Set $j_k(\infty)=0$ in this case.
For $h_*$ the strong maximum principle on $D_+$ with zero boundary
values gives $j_{h_*}(t)>0$ at every finite time, since $h_*\ge0$
there and $h_*(q_1)=1/2$.

At scale $\delta_i=B_i(0)=b(s_i)$ we have $c_i/\delta_i\to0$.
For $h$ in \eqref{eq:nearby}, heat evolution and
Proposition~\ref{prop:matching} give, at fixed times of smooth existence,
\[
 k_i(t)\longrightarrow e^{t\Delta}h\quad\text{off }q_1,q_2,
 \qquad \frac{B_i(t)}{B_i(0)}\longrightarrow j_h(t).
\]
The tori in Figure~\ref{fig:exterior} have the same initial neck and
$j_h(0)=1$, but a deformation away from the neck can change the first
zero of $j_h$.

\par\Needspace{12\baselineskip}
\begin{theorem}[Heat evolution of the waist and lifetime bounds]\label{thm:heat}
\pdfbookmark[2]{Theorem \thetheorem. Heat evolution of the waist and lifetime bounds}{result.heat}%
For the family \eqref{eq:nearby} set
\[
 \tau_0=\inf\{t>0:j_h(t)=0\},\qquad
 \tau_-=\inf\{t>0:j_h(t)<0\},
\]
with $\inf\varnothing=\infty$. Uniformly for $0\le t<T(L_i)$,
\begin{equation}\label{eq:heatlaw}
 \frac{B_i(t)}{B_i(0)},\qquad \frac{a_i(t)}{s_i},\qquad
 \left(\frac{\mathcal K_i(0)}{\mathcal K_i(t)}\right)^2
 \longrightarrow j_h(t).
\end{equation}
The lifetimes satisfy
\[
 \tau_0\le\liminf_{i\to\infty} T_{\mathrm{emb}}(L_i)
 \le\limsup_{i\to\infty}T(L_i)\le\tau_- .
\]
\end{theorem}

If $j_h$ changes sign at its first zero, both lifetimes converge to
that time. If $j_h$ stays positive at every finite time, both lifetimes
tend to infinity as $s_i\downarrow0$. Proving immortality for individual
flows requires a further argument, given in Section~\ref{sec:lifetimes}
for a family of initial potentials. For fixed $i$ it remains open whether
embeddedness can fail before the first singularity.

\subsection{Heat evolution on the normalization}\label{sec:exteriorheat}
Combining the two identities in \eqref{ident} gives the exact equation
\begin{equation}\label{eq:scalarheat}
 \partial_t k_i=\frac{\theta_i}{\delta_i}
 =\frac{\theta_i}{\sin\theta_i}\frac{1}{J_i}\,\Delta k_i .
\end{equation}
On compact exterior sets $J_i\to1$ and $\theta_i/\sin\theta_i\to1$
smoothly by Section~\ref{sec:exteriorflow}, with the quotient defined
as one at zero. Thus we recover the heat equation
of the linearized flow (cf.~\cite[Lemmas~2.1 and~2.3]{TY} with
the opposite sign for $\Delta$). Lemma~\ref{lem:sliceaction}
will allow us to pass across the two punctures.

For Theorem~\ref{thm:heat} we take $\delta_i=b(s_i)$ at time zero.
Since the waist action may be much smaller at late times
(Section~\ref{sec:iteration} and Corollary~\ref{cor:rates}), we allow the
time origin and scale to vary with $i$, fixing $\delta_i$ on each interval.
\par\Needspace{13\baselineskip}
\begin{proposition}[Heat evolution under time translation]\label{exterior}
Translate smooth intervals of \eqref{eq:nearby} to $[0,t_i]$, where $t_i\to t\in[0,\infty]$.
Alternatively, take such intervals with starting times tending to infinity on a fixed immortal flow with $c=0$.
For the scale in Definition~\ref{def:exteriorpotential} assume
\begin{equation}\label{eq:window}
 \delta_i\to0^+,\qquad c_i/\delta_i\to\xi\in[0,\infty),\qquad
 \Theta_i(0)\le A\delta_i .
\end{equation}
Along any subsequence with $k_i(0)\to k$ as in
Lemma~\ref{lem:sliceaction}, we have
\begin{equation}\label{eq:windowlimit}
k_i(t_i)\longrightarrow e^{t\Delta}k,\qquad
 \frac{B_i(t_i)}{\delta_i}\longrightarrow\xi+j_k(t),\qquad
 \frac{\Theta_i(t_i)}{\delta_i}\longrightarrow
       \norm{\Delta e^{t\Delta}k}_\infty,
\end{equation}
where $e^{\infty\Delta}k=0$ and the last limit is asserted only for $t>0$.
The first convergence is in $C^1_{\rm loc}(\widetilde C_0^*)$.
For $t>0$ it is smooth there, as is
$\theta_i(t_i)/\delta_i\to\Delta e^{t\Delta}k$.
\end{proposition}
\begin{proof}
By the maximum principle $v_i=\theta_i/\delta_i$ satisfies $|v_i|\le A$ on every
slice, so Lemma~\ref{lem:sliceaction} applies throughout. Since
$\partial_t k_i=v_i$ by \eqref{ident}, compactness gives the claimed
$C^1_{\rm loc}$ convergence if $t=0$.

For $0<t\le\infty$, the slice bounds and interior estimates for
\eqref{eq:scalarheat} give, after extraction, smooth local convergence
of $k_i(t_i+s),v_i(t_i+s)$ to $\widehat k,\partial_s\widehat k=\Delta\widehat k$
on $\widetilde C_0^*\times(-t,0]$. By Lemma~\ref{lem:sliceaction},
$\widehat k(s)$ is odd with $\|\widehat k(s)\|_{C^{0,1}}\le C(\xi+A)$.
At each puncture choose $\chi_r$ zero on $B_r$ and one off $B_{2r}$,
with $|\nabla\chi_r|\le C/r$. For any smooth test function $\varphi$,
\[
 \left|\int\varphi\langle\nabla\widehat k,\nabla\chi_r\rangle\,\dd\mu_{\widetilde C_0}\right|
 \le C_\varphi r^{-1}\Area(B_{2r}\setminus B_r)=O(r).
\]
All other cutoff errors are $O(r^2)$, so the weak heat equation holds on the sphere.

For finite $t$, $\|\widehat k(s)-k\|_\infty\le A(t+s)$ gives
$\widehat k(s)=e^{(t+s)\Delta}k$ by uniqueness.
If $t=\infty$, test the heat equation against any odd eigenfunction
$\psi$ of $-\Delta$ with eigenvalue $\lambda$. For $s\le0$,
\[
 e^{\lambda m}\langle\widehat k(s),\psi\rangle
 =\langle\widehat k(s-m),\psi\rangle=O(1).
\]
Since $\lambda>0$, letting $m\to\infty$ gives $\widehat k\equiv0$.

For $0<\eta<t$, apply Lemma~\ref{lem:exteriorcontrol} to $v_i$ on
$[t_i-\eta,t_i]$. Exterior convergence gives
\[
 \limsup_i\|v_i(t_i)\|_\infty
 \le\sup_{-\eta\le s\le0}\|\Delta\widehat k(s)\|_\infty+Ad^2/\eta .
\]
Let $d\downarrow0$ and then $\eta\downarrow0$. Local convergence on
the dense punctured sphere gives the reverse bound.
Proposition~\ref{prop:matching} gives the action limit in all cases.
\end{proof}

\subsection{Geometry at positive waist action}\label{sec:neckregularity}
Nonnegativity in Proposition~\ref{prop:matching} gives the upper
lifetime bound. For the lower bound we compare the neck with $uv=1$
to rule out curvature blow-up and loss of embeddedness.
Li and \Sz\ \cite[\S1.2, Theorem~3]{LS} study exact flows in $\C^n$
with bounded angle and area ratios. When a tangent flow consists of
two transverse planes of multiplicity one, they obtain an exact Lawlor
neck along a type~II blow-up sequence. Here the waist action sets the
scale across a family of flows without any hypothesis on tangent flows.

\par\Needspace{13\baselineskip}
\begin{lemma}[Geometry at positive waist action]\label{lem:positive}
Suppose the slices of Section~\ref{sec:inneraction} satisfy
$B_i>0$ and $c_i+\Theta_i=O(B_i)$. Eventually $F_i$ is an embedding.
In the coordinates \eqref{chart},
$a_i^{-1/2}L_i(t_i)\to\{uv=1\}$ smoothly on compact sets in $g_p$.
Moreover,
\begin{equation}\label{eq:modelcurvature}
 \sqrt{a_i}\,\mathcal K_i(t_i)\to C_*:=\sup_{\{uv=1\}}|\sff|_{g_p},
 \qquad \|H_{i,t_i}\|_\infty\to0 .
\end{equation}
\end{lemma}
\begin{proof}
For $\ell_i\ge\sqrt{a_i}$ tending to zero, \eqref{eq:slicescale} and
monotonicity give $\epsilon_i=O(B_i)=O(b(\ell_i^2))$.
Corollary~\ref{cor:actionscale} applies with $A_i=a_i/\ell_i^2$.
At $\ell_i=\sqrt{a_i}$, $A_i=1$ gives convergence to $\{uv=1\}$.

For $x\in T^2$ put $R_i(x)=\sqrt{a_i}+\dist_X(F_i(x),p)$.
If $F_i(x_i)\to p$, take $\ell_i=R_i(x_i)$ and pass to a subsequence with
$A_i\to A$ and $F_i(x_i)/\ell_i\to Y$ in the chart. Then $Y$ is regular
on $UV=A$ since $|Y|_{g_p}+\sqrt A=1$. Smooth embedded convergence
near $Y$ by Corollary~\ref{cor:actionscale} and exterior convergence
away from $p$ exclude double points and give, uniformly on the source,
\[
 R_i|\sff_i|+\sum_{j=1}^4 R_i^j|\nabla^j\theta_i|\le C .
\]
On these charts, interpolation between orders zero and four gives
$R_i|\nabla\theta_i|\le C\Theta_i^{3/4}$. Since $\Theta_i=O(B_i)$, \eqref{eq:log} gives
\[
 \|H_i\|_\infty=\|\nabla\theta_i\|_\infty
 \le C\frac{B_i^{3/4}}{\sqrt{a_i}}
 \le C a_i^{1/4}|\log a_i|^{3/4}\longrightarrow0 .
\]
Outside $B_{R\sqrt{a_i}}(p)$ we therefore have
$\sqrt{a_i}|\sff_i|\le C/R$. On compact sets at scale $\sqrt{a_i}$,
the rescaled second fundamental forms converge smoothly to that of
$\{uv=1\}$. Letting $R\to\infty$ gives
$\sqrt{a_i}\,\mathcal K_i(t_i)\to C_*\in(0,\infty)$, since the model
is not totally geodesic.
\end{proof}

We use the following continuation criterion for \eqref{eq:nearby}.
Suppose $B_i>0$ and $c_i+\Theta_i=O(B_i)$
uniformly on $[0,S_i)$ with $S_i\le T(L_i)$. Then
Lemma~\ref{lem:positive} on arbitrary slices gives embeddedness and
$\sqrt{a_i}\mathcal K_i\le2C_*$ for large $i$.
Thus $S_i=T(L_i)<\infty$ forces $\liminf_{t\uparrow S_i}B_i(t)=0$
by \cite[Proposition~3.11]{Smoczyk}.

\subsection{Proof of Theorem~\ref{thm:heat}}\label{sec:lifetimeproof}
\pushQED{\qed}
At scale $\delta_i=b(s_i)$ we have $c_i=o(\delta_i)$ and
$\Theta_i=O(\delta_i)$ throughout by \eqref{eq:initial} and the maximum
principle. On compact exterior sets $C_{s_i}$ has $z=s_i=o(\delta_i)$.
Put $\beta=\Real(z\,\dd\zeta)$. Since $\dd\beta=-\omega$ and $\beta$
vanishes at $z=0$, Cartan's formula gives the variation in direction $\mathcal V$,
$\nu^*(\mathcal L_{\mathcal V}\beta)=-\nu^*(\iota_{\mathcal V}\omega)$
(cf.~\cite[Remark~3.4]{McLean}).
Thus \eqref{eq:translation} and \eqref{eq:potential} give
\[
 \dd k_i(0)=(1-c_i/\delta_i)\nu^*(\iota_{Y-X_{\chi_i}}\omega)+o(1)
 \longrightarrow\dd(h_*+\nu^*\chi_\infty)=\dd h .
\]
Oddness fixes the constant, so $k_i(0)\to h$.

For arbitrary $0\le t_i<T(L_i)$ with $t_i\to t_*\in[0,\infty]$,
Propositions~\ref{exterior} and~\ref{prop:matching} give
\[
 \frac{B_i(t_i)}{\delta_i},\qquad\frac{a_i(t_i)}{s_i},\qquad
 \frac{z_i(\cdot,t_i)}{s_i}\longrightarrow j_h(t_*)\ge0
\]
uniformly on the waist for the last limit. Thus only finitely many
flows can persist past any $t$ with $j_h(t)<0$, giving the upper bound.

At time zero Lemma~\ref{lem:positive} gives $\sqrt{s_i}\mathcal K_i(0)\to C_*$.
If $j_h(t_*)>0$, then $B_i(t_i)\asymp\delta_i$, so the same lemma
gives $\sqrt{a_i(t_i)}\mathcal K_i(t_i)\to C_*$ and the squared ratio
tends to $j_h(t_*)$. Otherwise $r=\dist_X(\cdot,p)$ satisfies
$\max_{\Gamma_i}r^2\le C\sup_{\Gamma_i}z_i=o(s_i)$ since $v=\bar u$.
At a maximum along this source geodesic, $\nabla_X^2r^2\ge g_X$
gives $0\ge1-2r\mathcal K_i(t_i)$, so the ratio tends to zero.
Continuity of $j_h$ on $[0,\infty]$ now gives uniformity in \eqref{eq:heatlaw}.

For $0<t'<\tau_0$, \eqref{eq:heatlaw} gives $B_i\gtrsim_{t'}\delta_i$
up to $\min\{t',T(L_i)\}$ since $\min_{[0,t']}j_h>0$. As
$c_i+\Theta_i=O(\delta_i)$, the criterion after Lemma~\ref{lem:positive}
gives $T_{\mathrm{emb}}(L_i)\ge t'$. Let $t'\uparrow\tau_0$.
\popQED

\par\endgroup

\section{Finite and infinite lifetimes}\label{sec:lifetimes}

We choose $h_*$ and $\hext$ as in Lemma~\ref{lem:profiles}.
Varying $h_r=h_*-r\hext$ leaves the initial neck fixed since $\hext$
vanishes near $q_1,q_2$. For $r>1$ we prescribe the first sign change of
$j_{h_r}$, hence the limiting lifetime by Theorem~\ref{thm:heat}.
For $0\le r\le1$, $j_{h_r}$ stays positive at finite times but tends
to zero. Thus Theorem~\ref{thm:heat} gives lifetimes tending to infinity,
but the absolute error in \eqref{eq:heatlaw} may exceed $j_{h_r}(t)$
at late times for fixed $s$.

Let $\lambda_1<\lambda_2$ be the first two distinct odd eigenvalues of
$-\Delta$. Normalize the odd extension $\phi$ of the first Dirichlet
eigenfunction on $D_+$ by $\phi(q_1)=1/2$, so $\phi(q_1)-\phi(q_2)=1$.
If the limiting potential at a positive elapsed time in \eqref{eq:windowlimit}
is $A\phi$ with $A\ge0$, then at that endpoint
\[
 \frac{B_i}{\delta_i}\to\xi+A,\qquad
 \frac{\Theta_i}{\delta_i}\to A\|\Delta\phi\|_\infty .
\]
We therefore set
\begin{equation}\label{eq:latescale}
 D_i(t):=c_i+\frac{\Theta_i(t)}{\|\Delta\phi\|_\infty},
\end{equation}
so that $D_i/\delta_i\to\xi+A$ in this case.
For $0\le r<1$ the first odd coefficient of $h_r$ is positive.
We prove $B_i\asymp D_i$ throughout the flow and
$D_i(t)>e^{-\gamma}D_i(t-1)$ at late times for $\lambda_1<\gamma<\lambda_2$.
This prevents finite-time collapse. At $r=1$ the coefficient vanishes
and immortality remains open.

For $0\le r<1$ and $c=0$, we have $\|\sff\|_\infty\to\infty$ and
$\|H\|_\infty\to0$ as $t\to\infty$ (Corollary~\ref{cor:rates}), as in
the Gibbons--Hawking examples of Lee and Tsai~\cite[Theorem~1.1]{LT26}.

\subsection{Construction of the heat profiles}\label{sec:prescribe}
For odd $k$ set $\alpha(k)=\langle k,\phi\rangle/\|\phi\|_2^2$.
For admissible $h_*\ge0$ on $D_+$, $j_{h_*}>0$ by Section~\ref{sec:heat}.
By linearity,
\[
 j_{h_r}(t)=j_{h_*}(t)(1-r\ell(t)),\qquad
 \ell(t):=\frac{j_{\hext}(t)}{j_{h_*}(t)} .
\]

\begin{lemma}[Monotonicity of the heat ratio]\label{lem:profiles}
There exist an admissible $h_*$ nonnegative on $D_+$ and a smooth
odd function $\hext$ vanishing near $q_1,q_2$ such that
\[
 \ell(0)=0,\qquad \ell'(t)>0\quad(t>0),\qquad
 \alpha(\hext)=\alpha(h_*)>0 .
\]
\end{lemma}

See Appendix~\ref{app:ratio} for the construction.
Simplicity of the first Dirichlet eigenvalue, spectral expansion
and one unit of heat smoothing give
\begin{equation}\label{gap}
 \norm{e^{\lambda_1t}e^{t\Delta}k-\alpha(k)\phi}_{C^2}
 \le C e^{-(\lambda_2-\lambda_1)t}\norm{k}_\infty
 \qquad(t\ge1).
\end{equation}
Thus $e^{\lambda_1t}j_k(t)\to\alpha(k)$, so Lemma~\ref{lem:profiles} gives
\[
 \lim_{t\to\infty}\ell(t)=\frac{\alpha(\hext)}{\alpha(h_*)}=1,\qquad
 \alpha(h_r)=(1-r)\alpha(h_*).
\]
Hence $\tau_0=\tau_-=\infty$ for $0\le r\le1$. For $r>1$ both equal
the simple zero $\tau(r)=\ell^{-1}(1/r)$. Since $\ell'>0$ on $(0,\infty)$,
$\tau:(1,\infty)\to(0,\infty)$ is a decreasing diffeomorphism.
For $s_i\downarrow0$ and $r_i\to r\ge0$, take $L_i=M_{s_i}^{r_i}$ or
$L_i=L_{s_i}^{r_i}$. By Section~\ref{sec:translate}, both choices give
$h=h_r$ in \eqref{eq:nearby} with $\chi_i=r_i\chi$.
Theorem~\ref{thm:heat} gives Table~\ref{tab:profiles} for
$\Tsel\in\{T_{\mathrm{emb}},T\}$.

\begin{table}[!ht]
\caption{Lifetime limits for $M_{s_i}^{r_i}$ and $L_{s_i}^{r_i}$}\label{tab:profiles}
\centering
\renewcommand{\arraystretch}{1.18}
\begin{tabular}{@{}clcc@{}}
\hline
Parameter & $j_{h_r}(t)$ at finite times & $\alpha(h_r)$ & $\lim_{i\to\infty} \Tsel(L_i)$ \\
\hline
$r>1$ & changes sign at $\tau(r)$ & $<0$ & $\tau(r)$ \\
$r=1$ & positive & $0$ & $\infty$ \\
$0\le r<1$ & positive & $>0$ & $\infty$ \\
\hline
\end{tabular}
\end{table}

\subsection{The first odd eigenmode and immortality}\label{sec:iteration}
In the last two rows of Table~\ref{tab:profiles} the lifetimes tend to infinity,
but only for $0\le r<1$ is the first odd coefficient positive.

\par\Needspace{8\baselineskip}
\begin{theorem}[Immortality from the first odd eigenmode]\label{thm:immortalneck}
\pdfbookmark[3]{Theorem \thetheorem. Immortality from the first odd eigenmode}{result.infinite}%
In \eqref{eq:nearby} assume $j_h(t)>0$ for every finite $t\ge0$
and $\alpha(h)>0$.
For large $i$ the flow stays embedded forever with $a_i(t)>0$.
As $t\to\infty$, $a_i(t)\to b^{-1}(c_i)$ and the flow converges to
$C_{b^{-1}(c_i)}$ smoothly off $p$ and everywhere if $c_i>0$.
\end{theorem}

By the maximum principle $D_i$ is nonincreasing, and
$0<D_i\asymp\epsilon_i$ by \eqref{eq:slicescale} and Lemma~\ref{lem:sliceaction}.
Although $c_i=o(b(s_i))$, $c_i/D_i$ need not vanish at late times.

\par\Needspace{12\baselineskip}
\begin{proposition}[Dominance of the first odd eigenmode at late times]\label{prop:latemode}
Under the hypotheses of Theorem~\ref{thm:immortalneck}, for each
$\lambda_1<\gamma<\lambda_2$ there is $t_0>1$ such that, for all large $i$,
\begin{equation}\label{eq:delay}
 D_i(t)>e^{-\gamma}D_i(t-1)\qquad(t_0\le t<T(L_i)).
\end{equation}
For $t_i\to\infty$ with $t_i<T(L_i)$, set $\delta_i=D_i(t_i)$.
Then $B_i(t_i)/\delta_i\to1$ and, whenever $c_i/\delta_i\to\xi$,
\[
 k_i(t_i)\longrightarrow(1-\xi)\phi
 \quad\text{in } C^1_{\rm loc}(\widetilde C_0^*),
\]
where $k_i$ is normalized at scale $\delta_i$.
For fixed sufficiently large $i$ with $c_i=0$ and $T(L_i)=\infty$,
the same limits hold with $\xi=0$ as $t\to\infty$, normalizing at
$D_i(t)$ for each observation time $t$.
\end{proposition}
\begin{proof}
Theorem~\ref{thm:heat} gives $T(L_i)\to\infty$. By \eqref{eq:windowlimit}
at scale $b(s_i)$, locally uniformly for $t>1$,
\[
 \frac{D_i(t-1)}{D_i(t)}\longrightarrow
 \frac{\|\Delta e^{(t-1)\Delta}h\|_\infty}{\|\Delta e^{t\Delta}h\|_\infty}.
\]
Since $\alpha(h)>0$, the denominator is positive and by \eqref{gap}
the limit tends to $e^{\lambda_1}<e^\gamma$. Choose $t_0$ so the
limit stays below $e^\gamma$ for $t\ge t_0$. Any first equality
times in \eqref{eq:delay} must therefore tend to infinity.

Take $t_i\to\infty$ with \eqref{eq:delay} strict on $[t_0,t_i)$,
allowing equality at $t_i$. Even in that case the backward bound
excludes higher modes in the limit and forces strict inequality at $t_i$.
Fix $\delta_i=D_i(t_i)\le D_i(0)\to0$ and extract
$c_i/\delta_i\to\xi$ and $k_i(t_i)\to k_\infty$ by Lemma~\ref{lem:sliceaction}.
For each fixed integer $m\ge2$, we iterate \eqref{eq:delay} and apply the same
lemma to obtain, after further extraction,
\[
 D_i(t_i-m)\le e^{\gamma m}\delta_i,\qquad
 k_i(t_i-m)\to g_m,\qquad \|g_m\|_\infty\le Ce^{\gamma m}
\]
with $C$ independent of $m$. By Proposition~\ref{exterior},
$k_\infty=e^{m\Delta}g_m$. We repeat its spectral argument with
backward growth $O(e^{\gamma m})$ in place of $O(1)$.
For any odd eigenfunction $\psi$ of $-\Delta$ with eigenvalue $\lambda$,
\[
 e^{\lambda m}\langle k_\infty,\psi\rangle
 =\langle g_m,\psi\rangle=O(e^{\gamma m}).
\]
For $\lambda\ge\lambda_2>\gamma$ the fixed coefficient of $k_\infty$
must vanish, hence so does that of every $g_m$.
Thus $k_\infty=A\phi$ and $g_m=Ae^{\lambda_1m}\phi$.
Nonnegativity of the limiting waist action in Proposition~\ref{prop:matching}
at $t_i-m$ gives $\xi+Ae^{\lambda_1m}\ge0$ for every $m\ge2$.
Letting $m\to\infty$ yields $A\ge0$.

Apply \eqref{eq:windowlimit} from $t_i-2$ at elapsed times two and one.
Since $A\ge0$, \eqref{eq:latescale} gives
$1=D_i(t_i)/\delta_i=\xi+A+o(1)$ and $B_i(t_i)/\delta_i\to\xi+A=1$.
As $\xi\ge0$,
\[
 \lim_i\frac{D_i(t_i-1)}{D_i(t_i)}
 =\xi+Ae^{\lambda_1}
 \le(\xi+A)e^{\lambda_1}=e^{\lambda_1}<e^\gamma .
\]
This rules out a first equality and gives $A=1-\xi$ at arbitrary late times.
On a fixed immortal flow with $c=0$, \eqref{eq:delay} holds and $D(t)\to0$
by Section~\ref{sec:exteriorflow}, so the same argument gives $\xi=0$, $A=1$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:immortalneck}]
\pdfbookmark[3]{Proof of Theorem \getrefnumber{thm:immortalneck}}{proof.immortalneck}%
On bounded intervals \eqref{eq:heatlaw} gives
$B_i\gtrsim b(s_i)\gtrsim D_i(0)\ge D_i(t)$, while $B_i/D_i\to1$
at late times by Proposition~\ref{prop:latemode}. Since $|B_i|\le CD_i$,
we have $B_i\asymp D_i>0$ throughout.
The criterion after Lemma~\ref{lem:positive} gives embeddedness and
excludes a finite $T=T(L_i)$, since $T>t_0+1$ for large $i$ by
Theorem~\ref{thm:heat} and \eqref{eq:delay} gives
$\liminf_{t\uparrow T}D_i(t)\ge e^{-\gamma}D_i(T-1)>0$.

For fixed large $i$, Theorem~\ref{immortal} gives the stated convergence
and $z_i\to b^{-1}(c_i)$ uniformly. Since $\Theta_i\to0$ by smooth
convergence if $c_i>0$ and Section~\ref{sec:exteriorflow} otherwise,
\eqref{eq:slicescale} gives $a_i\to b^{-1}(c_i)$.
\end{proof}

\subsection{Proof of Theorem~\ref{main:B} and asymptotic collapse}\label{sec:proofB}
\begin{proof}[Proof of Theorem~\ref{main:B} and Corollary~\ref{cor:classes}]
\pdfbookmark[3]{Proof of Theorem B and Corollary \getrefnumber{cor:classes}}{proof.mainB}%
Section~\ref{sec:translate} gives $M_s^r\in\HH$, $L_s^r\hsim C_{s^2}$
and the initial bounds and tests. Lemma~\ref{lem:nodalintersection}
gives nonattainment in $\HH$ and distinct classes for the regular fibers.
For $r_i\to r\ge0$ the lifetime limits follow from Table~\ref{tab:profiles},
and every sequence of singular points tends to $p$ by Lemma~\ref{lem:exteriorsmooth}.
For $r<1$ the last row of the table and Theorem~\ref{thm:immortalneck} give
immortality with limits $C_0$ and $C_{s^2}$, respectively. Compactness and continuity of $\tau$ give
the asserted uniformity.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:prescribed}]
For finite $u$ choose $r>1$ with $\tau(r)=2u$ and let $N_t$ be the flow
from $M_s^r$. By Theorem~\ref{main:B}, $t_s=\Tsel(N_0)-u\to u$ and
$T_{\mathrm{emb}}(N_0)\to2u$. Thus $0<t_s<T_{\mathrm{emb}}(N_0)$
for small $s$. The slice $L=N_{t_s}$ lies in $\HH$ by exactness of the
mean curvature form and has $\Tsel(L)=u$ by uniqueness
\cite[Proposition~3.2]{Smoczyk} and maximality. For $u=\infty$ take $L=M_s^0$.
In either case the angle and calibration energy bounds of
Section~\ref{sec:translate} persist along the flow by the maximum
principle and area decay. For small $s$ they give the $\e$ bound and
both inequalities by Proposition~\ref{prop:both}.
\end{proof}

\par\Needspace{18\baselineskip}
For $0\le r<1$ and sufficiently small $s$, the first odd eigenmode
determines the collapse rate of the neck in Theorem~\ref{main:B},
giving $\log\mathcal K(t)\sim\lambda_1t/2$.
In the Gibbons--Hawking examples,
Lee and Tsai~\cite[Theorem~6.2, (6.4)]{LT26} obtain
$\log\|\sff\|_\infty\asymp\sqrt t$.

\begin{corollary}[Collapse at infinite time]\label{cor:rates}
\pdfbookmark[3]{Corollary \thecorollary. Collapse at infinite time}{result.rates}%
Under the hypotheses of Theorem~\ref{thm:immortalneck}, fix any
sufficiently large $i$ with $c_i=0$ and suppress the index $i$.
As $t\to\infty$, the rescaled surfaces $a(t)^{-1/2}L_t$ converge
in the coordinates \eqref{chart} to $\{uv=1\}$ smoothly on compact
sets in $g_p$, and
\[
 \sqrt{a(t)}\,\mathcal K(t)\to C_*,\qquad \|H\|_\infty\to0 .
\]
The waist area and the inverse square of the maximum curvature satisfy
\begin{equation}\label{eq:neckrates}
 \frac{a(t+u)}{a(t)}\to e^{-\lambda_1u},\qquad
 \frac{\mathcal K(t)^2}{\mathcal K(t+u)^2}\to e^{-\lambda_1u}
\end{equation}
uniformly for $u\ge0$. In particular,
\[
 \frac{\log a(t)}{t}\to-\lambda_1,\qquad
 \frac{\log\mathcal K(t)}{t}\to\lambda_1/2 .
\]
\end{corollary}
\begin{proof}
Let $t_j\to\infty$ and $u_j\ge0$ with $u_j\to u\in[0,\infty]$.
At scale $\delta_j=D(t_j)\sim B(t_j)$ the potentials at $t_j$ converge
to $\phi$ by Proposition~\ref{prop:latemode}.
Since $\Theta(t_j)=\delta_j\|\Delta\phi\|_\infty$, Proposition~\ref{exterior} gives
$B(t_j+u_j)/B(t_j)\to j_\phi(u)=e^{-\lambda_1u}$, with value zero at infinity.
By \eqref{eq:scale} the area ratio has the same limit.
Lemma~\ref{lem:positive} gives the rescaled model, $\|H\|_\infty\to0$
and $\sqrt{a(t)}\,\mathcal K(t)\to C_*$, so the curvature ratio has the same limit.
Compactness of $[0,\infty]$ gives uniformity in \eqref{eq:neckrates}.
Summing $\log(a(t+1)/a(t))$ and using uniformity for $0\le u\le1$
on the last partial interval gives $\log a(t)/t\to-\lambda_1$.
The curvature rate follows from
$\log\mathcal K(t)=-\tfrac12\log a(t)+\log C_*+o(1)$.
\end{proof}

\clearpage\appendix
\section{Local regularity for the rescaled flows}\label{app:regularity}

We consider both late-time translates of a fixed immortal flow
and the extended flows of Section~\ref{sec:exteriorflow}. Only the
latter require an extension through the initial time.
For that extension a uniform
tubular cutoff on the compact exterior extends
$(\partial_t F_{i,t})^\perp-H_{i,t}$ to a field on $X$, uniformly
Lipschitz in time in every $C^m(X)$ and zero for $t\ge0$.

An isometric embedding $\Phi:X\to\R^N$ adds the force
$-\operatorname{tr}_V\sff_\Phi$ on each tangent plane $V$. Thus
$\widehat F=\Phi\circ F_{i,s}$ in normal parametrization satisfies
$\partial_s\widehat F=H^{\rm e}+\mathcal F$, with Euclidean mean curvature
$H^{\rm e}$ and uniformly bounded normal force $\mathcal F$.
For a pole $(y,T)$ write $\varrho_s=(4\pi(T-s))^{-1}e^{-|\widehat F-y|^2/(4(T-s))}$.
First variation on the closed source gives the forced Brakke identity
with multiplicity on either side of zero. By Sun
\cite[Corollary~2.8, (2.19)]{Sun}, for $a<b<T$ in the flow interval,
\[
 \int\varrho_b\,\dd\mu_b\le e^{\|\mathcal F\|_\infty^2(b-a)/4}
 \int\varrho_a\,\dd\mu_a .
\]
For $a<0<b$ this follows by continuity at zero and composition.
For $t\ge1$ on the fixed flow or $t\ge-1/2$ on the extended flows, comparison with
$t-1/2$ at pole time $t+r^2$ and the total area bound give uniformly
bounded Gaussian ratios, hence area $O(r^2)$ in balls of radius $r$.

Translate a smooth time $t_i\ge0$ to zero and dilate parabolically by
factors $\ge1$. Suppose the area measures converge on each slice of a
fixed backward interval to a static limit. Center the coordinates at
a smooth multiplicity-one point of this limit.

Fix $\epsilon<1$ as in \cite[Theorem~4.1]{White}. For small fixed
$r<1/2$ the limiting Gaussian integral based at this point at time zero
is below $1+\epsilon/4$ on the slice $-r^2$. The uniform ratio bound
is dilation invariant. Thus \cite[Lemma~7.1]{White} gives uniform
convergence on this slice for poles in $\overline B_\rho\times[-\rho^2,0]$,
since the scales lie in $[\sqrt{r^2-\rho^2},r]$. Taking $\rho\ll r$
and then $i$ large bounds these integrals by $1+\epsilon/2$.
At scales below $\rho$ the comparison slices lie after $-r^2$ since
$2\rho^2<r^2$, so forced monotonicity bounds the ratios by
$e^{Cr^2}(1+\epsilon/2)<1+\epsilon$. Each preimage contributes one
to the limiting density even for coincident tangent planes. Hence
the flow is embedded in this cylinder.

Truncation at zero gives a proper
parabolic $C^{2,\alpha}$ flow in $B_\rho\times(-\rho^2,\infty)$ with local
ratios bounded by the full ones. Under dilation the forcing remains uniformly
Lipschitz in space, time and plane. Thus \cite[Remark~3.3 and Theorem~4.1]{White}
gives local $C^{2,\alpha}$ bounds. Spatial differentiation of the graph
equation and interior Schauder estimates give all spatial bounds, hence
smooth convergence on the forward flow.

\clearpage\section{Monotonicity of the heat ratio}\label{app:ratio}

\begin{proof}[Proof of Lemma~\ref{lem:profiles}]
Let $K_t$ be the Dirichlet heat kernel on $D_+$ and $q=q_1$.
In a normal ball about $q$ contained in $D_+$, let $P_x g$ denote
the arclength average on $\partial B_\rho(q)$ for $x=\rho^2$,
with $P_0 g=g(q)$. Set $A(t,x)=P_x K_t(q,\cdot)>0$ for $t>0$.
We shall choose nonnegative radial profiles on $D_+$, with $h_*$
supported near $q$ and $\hext$ in a surrounding annulus. To make
$j_{\hext}/j_{h_*}$ increase, it suffices that the logarithmic time
derivative of $A$ be larger on the outer circles. We claim that
for some $\e>0$,
\[
 \partial_x\partial_t\log A(t,x)>0
 \quad(t>0,\ 0\le x\le\e).
\]

In normal coordinates $P_x g$ is the angular average of $gJ$ divided
by that of $J$, where $J$ is the volume density. Both averages are
even in $\rho$. Since $J=1+O(\rho^2)$, the density terms cancel to
second order in the quotient, giving
$P_x g=g(q)+x\Delta g(q)/4+O(x^2)$ for smooth $g$.

The Dirichlet kernel $K_t$ is the symmetric minimal heat kernel on $D_+$.
On a smaller closed normal ball the pairs $(q,y)$ avoid the cut locus
and satisfy strong localization since $\dist(q,y)<\dist(q,\partial D_+)$.
Thus \cite[Theorem~1.4]{NeelSacchelli} gives, for small $t>0$,
\[
 K_t(q,y)=t^{-1}e^{-\dist(q,y)^2/(4t)}U(t,y),\qquad
 \inf U>0,\qquad \|U\|_{C_y^2}+\|\partial_t U\|_{C_y^2}=O(1).
\]
Evenness in $\rho$ makes $P_\cdot:C^2\to C^1$ bounded up to $x=0$
since $\partial_x=(2\rho)^{-1}\partial_\rho$. Hence
$A=t^{-1}e^{-x/(4t)}P_x U$ gives
$\partial_x\partial_t\log A=1/(4t^2)+O(1)$ uniformly.

It remains to treat $t\ge t_0$ for fixed small $t_0>0$. Put
$W=A^2\partial_x\partial_t\log A=A A_{tx}-A_x A_t$.
For $H(t)=K_t(q,q)$ the circle expansion gives $A_x(t,0)=H'(t)/4$.
Writing $p_\lambda=\Pi_\lambda(q,q)$ for the diagonal of the
Dirichlet spectral projection, we obtain
\[
 4W(t,0)=HH''-(H')^2
 =\sum_{\lambda<\mu}(\mu-\lambda)^2p_\lambda p_\mu e^{-(\lambda+\mu)t}.
\]
Let $\mu_*$ be the least eigenvalue above $\lambda_1$ with
$p_{\mu_*}>0$, which exists since $H(0+)=\infty$. The first term
gives $W(t,0)\ge c e^{-(\lambda_1+\mu_*)t}$.

Set $R=e^{\lambda_1t}A$ and $S=e^{\mu_*t}(\partial_t+\lambda_1)A$.
Both extend continuously to $t=\infty$ in $C_x^1$, with limits
$P_x\Pi_{\lambda_1}(q,\cdot)$ and
$(\lambda_1-\mu_*)P_x\Pi_{\mu_*}(q,\cdot)$, respectively.
Indeed $p_\lambda=0$ implies $\Pi_\lambda(q,\cdot)=0$. Spectral expansion
and heat smoothing over time $t_0/2$ give convergence in $C_y^2$
before averaging, and $P_\cdot:C_y^2\to C_x^1$ is bounded. Hence
\[
 e^{(\lambda_1+\mu_*)t}W=RS_x-R_xS
\]
is continuous up to $t=\infty$ and bounded below by $c>0$ at $x=0$.
Compactness of $[t_0,\infty]$ gives positivity for all sufficiently
small $x\ge0$, proving the claim.

Choose nonnegative smooth radial functions $h_*,\hext$ on $D_+$,
with $h_*=1/2$ near $q$, supported respectively in $\{\rho<a\}$
and $\{a<\rho<b\}$, where $0<a<b<\sqrt\e$ and $\hext\not\equiv0$.
Extend both oddly. For either function $g$ and $t>0$,
\[
 j_g(t)=2\int_0^b g(\rho)|\partial B_\rho|A(t,\rho^2)\,\dd\rho>0 .
\]
Thus $j_g'/j_g$ is a weighted average of $\partial_t\log A$ over
the support of $g$. The strict ordering of the radii gives
$j_{\hext}'/j_{\hext}>j_{h_*}'/j_{h_*}$, hence $\ell'>0$.
The supports give $\ell(0)=0$. Since $\phi>0$ on $D_+$, rescaling
$\hext$ by $\alpha(h_*)/\alpha(\hext)>0$ gives the normalization
and preserves $\ell'>0$.
\end{proof}

\clearpage
\enlargethispage{23pt}

\medskip
\begingroup
\linespread{1}\fontsize{9.5}{10.5}\selectfont
\setlength{\parskip}{0pt}
\noindent\textit{Jia-Lin Hsu:} Department of Mathematics, University of California, Santa Barbara, CA 93106, USA\\
\textit{Email:} \href{mailto:jia-lin@ucsb.edu}{\nolinkurl{jia-lin@ucsb.edu}}\par
\smallskip
\noindent\textit{Chun-Kai Lien:} Department of Mathematics, National Taiwan University, Taipei 106, Taiwan\\
\textit{Email:} \href{mailto:d13221002@ntu.edu.tw}{\nolinkurl{d13221002@ntu.edu.tw}}\par
\endgroup
\end{document}